%% file: bohr.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Bohr chaos and the weights detected by generic orbits},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\N}{\mathbb N}
\newcommand{\T}{\mathbb T}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\cP}{\mathcal P}
\newcommand{\cA}{\mathcal A}
\newcommand{\cM}{\mathcal M}
\newcommand{\cL}{\mathcal L}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ra}{\longrightarrow}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\vp}{\varphi}

\newcommand{\htop}{h_{\rm top}}
\newcommand{\Prof}{\mathcal P_z}
\newcommand{\corr}{\mathcal C}
\newcommand{\B}{\mathsf B}
\newcommand{\D}{\mathsf D}
\newcommand{\V}{\mathsf V}

\begin{document}
\begin{center}
{\LARGE\bfseries Bohr chaos and the weights detected\\[3pt]
by generic orbits\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
We give negative answers to three questions of Matan Tal
about Bohr chaos. A single mixing binary subshift of arbitrarily
small positive entropy detects, by its coordinate function,
every bounded weight that can correlate with a generic point
in any compact metric system. All its points are generic,
possibly for nonergodic measures. It misses the signs of
$\cos(2\pi n\log n)$. For each $0<h\le\infty$ we also give
a mixing homeomorphism of entropy $h$ missing the same weight
and realizing every ergodic automorphism of entropy at most $h$.

We compute the best correlation with a generic point by
finite transport problems. A second test only matches blocks
of the weight with one another. Its score lies between the
square of the optimal correlation and the correlation itself.
Every allowed pair occurs for signs. We also characterize
all possible curves of the best correlation as a function
of the entropy budget. Each curve is realized by a single
sign sequence and may jump from zero to one at the origin.

The key constraint on a joining is independence of the
generic partner from relative time $n/N$. We realize all
joinings with this constraint. A variation inequality and
two contractions allow us to preserve entropy in a universal
model.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.24em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\input{problem}
\input{time}
\input{blocks}
\input{phase}
\input{crossings}
\input{lifting}
\input{binary}
\input{cone}
\input{universal}
\input{fixed}
\input{budgets}
\input{zero}
\input{curves}
\input{arithmetic}
\input{references}

\end{document}

%% file: problem.tex
\section{Can one test Bohr chaos on generic weights?}\label{sec:problem}

Suppose we test a dynamical system against every sequence of
signs which has a frequency for each finite word. Even if we
add every bounded real or complex sequence with a limiting
distribution of blocks, a weight as simple as
\begin{equation}\label{eq:escape}
                  u_n=\sgn\cos(2\pi n\log n),\qquad n\ge1,
\end{equation}
can escape the test. There is a single system which sees all
the nontrivial weights in this list and is orthogonal to $u$.
It can have just two symbols. In a different construction
we can even require the system to carry a copy of every
measure-preserving automorphism.

A system $(X,S)$ here consists of a compact metric space
and a continuous self-map. We say that it \emph{detects} a
bounded real weight $a=(a_n)_{n\ge0}$ if
\begin{equation}\label{eq:cor}
 \corr(a,x,f)=\limsup_{N\to\infty}
 \abs{\frac1N\sum_{n=0}^{N-1}a_n f(S^n x)}>0
\end{equation}
for some $x\in X$ and $f\in C(X,\R)$. The opposite condition
is orthogonality. The weight is nontrivial if the upper
Ces\`aro mean of $|a_n|$ is positive. Bohr chaos
\cite{FFRS,FSV} requires detection of every nontrivial
bounded weight. Taking real and imaginary parts gives the
same property for complex weights. Finite initial changes
do not matter. We use $\N_0=\{0,1,\ldots\}$,
$\sgn 0=1$ and natural logarithms.

A point $x$ is \emph{generic} if the empirical probabilities
$N^{-1}\sum_{n<N}\delta_{S^n x}$ converge weakly. Their limit
is invariant and may be nonergodic. A weight is generic if it
is generic in the shift on a closed disc containing its
values. Equivalently, each fixed length has a limiting block
distribution. The name $(f(S^n x))_{n\ge0}$ of a generic
point under a continuous observation is generic. Conversely
one can read any generic weight at the zeroth coordinate.

\begin{thm}[A single binary test]\label{th:binary}
For any $0<h<\log 2$ there is a topologically mixing subshift
$X\subset\{-1,1\}^{\Z}$ of entropy $h$ such that every point
of $X$ is generic. For every bounded real or complex $a$ the
following are equivalent.
\begin{enumerate}
\item Some generic point in some system detects $a$ with a
continuous observation.
\item For some $x\in X$ the means of $a_n x_n$ do not tend
to zero.
\end{enumerate}
In particular $X$ detects all nontrivial generic weights.
It is orthogonal to~\eqref{eq:escape}.
\end{thm}

For the assertion about generic weights, use their conjugates
as the observations, or one real coordinate. The endpoint
$h=\log 2$ is impossible since a proper binary subshift
omits a word and has entropy strictly smaller than $\log 2$.
Entropy zero is impossible by disjointness from the fair
Bernoulli shift, or the bound in Section~\ref{sec:arith}.

\subsection{Universal systems and optimal scores}

For real $a$ with $|a_n|\le1$ and $0\le h\le\infty$ put
\begin{equation}\label{eq:vh}
 \V_h(a)=\sup\{\corr(a,x,f):\ x\text{ generic},\
       \htop(S)\le h,\ \norm{f}_\infty\le1\},
 \qquad \B(a)=\V_\infty(a).
\end{equation}
Here we vary the system as well as the point and the real
continuous observation. Write $\htop$ for topological entropy
and use standard probability spaces for measured systems.
Isomorphism of measured systems is modulo null sets.

\begin{thm}[An optimal system at each entropy]\label{th:universal}
For each $0<h\le\infty$ there is a topologically mixing
homeomorphism $(X_h,S_h)$ with $\htop(S_h)=h$ such that
\begin{enumerate}
\item every point is generic, so the system is orthogonal
to~\eqref{eq:escape},
\item every probability-preserving automorphism whose ergodic
components have entropy at most $h$ almost surely is
isomorphic to $(X_h,S_h)$ with some invariant probability,
\item for every real weight as in~\eqref{eq:vh},
\[
           \sup_{x\in X_h,\ \norm{f}_\infty\le1}
                       \corr(a,x,f)=\V_h(a).
\]
\end{enumerate}
\end{thm}

Part 2 requires an entropy bound on components. A system of
finite topological entropy cannot realize every mixture whose
\emph{average} entropy meets that bound. Part 3 concerns
suprema, and the same observation need not work for all
weights. Both constructions allow fixed points. We impose no
minimality. In fact a system in which every point is generic
has at most one ergodic probability of full support. Two such
probabilities with different integrals of a continuous
function would give two dense sets of generic points. By
continuity, the points whose means approximate either integral
at arbitrarily large times would then form two residual sets
with nonempty intersection.

\subsect{Three questions}
Tal \cite[p.~3]{Tal} asks whether universality for systems
of smaller entropy implies Bohr chaos. In the sense of
realizing automorphisms up to measure isomorphism,
Theorem~\ref{th:universal} gives a negative answer.
For endomorphisms we give an unbounded-entropy variant
at the end of Section~\ref{sec:universal}.
After \cite[Theorem~2.2, pp.~4--5]{Tal} he asks whether it
suffices to test the generic points of ergodic shift measures
on the closed unit disc, and whether his necessary condition
in terms of ergodic joinings is sufficient.
Theorem~\ref{th:binary} answers both questions negatively.

Indeed take any ergodic system $(Z,T,\nu)$ and $g\in C(Z)$
nonzero in $L^1(\nu)$. For a generic $z$ with law $\nu$,
the weight $g(T^n z)$ is generic and nontrivial. A subsequential
limit of the empirical probabilities of $(T^n z,S^n x)$
gives an invariant joining in which $g$ and the coordinate
have nonzero product integral. In the ergodic decomposition
almost every first marginal is still $\nu$. Some component
retains a nonzero integral and its second marginal is ergodic.
This is the condition of \cite[Theorem~2.2]{Tal}, with the
same coordinate for all the tests.

\subsection{Why relative time enters}

If the first half of a long word consists of plus signs and
the second half of minus signs, its distribution on short
blocks is close to a mixture of two constant processes. An
unrestricted joining with that mixture can match every sign.
A generic partner facing such words along a sequence of
prefix lengths has the same mean on both halves, so the
two contributions cancel. This example only describes the
constraint at the indicated lengths. Other lengths must
also be examined in~\eqref{eq:cor}.

We keep $n/N$ in the empirical measure. The marginal of
the generic partner must be independent of this variable.
The lifting theorem of Section~\ref{sec:lift} will show
that, with freedom to choose a model, this is the full
additional constraint. Another consequence is a test using
only matchings of blocks of $a$. Compare two portions of the
prefix by pairing their blocks to maximize the mean product,
then average over the two portions. The limiting score $\D$
satisfies
\[
                      \B^2\le\D\le\B .
\]
Sections~\ref{sec:blocks} and~\ref{sec:phase} give the
precise limits and a family of signs filling this entire
region. In particular the vanishing test avoids a search
over dynamical systems.

\subsect{How much can a smaller system see?}
There is also an inverse problem. As we increase the entropy
budget $s$, which functions $s\mapsto\V_s(a)$ can occur?
For $0<s<H\le\log2$, the least possible ratio
$\V_s(a)/\V_H(a)$ for positive denominator follows a
rate-distortion curve and then a tangent line up to $(H,1)$.
Theorem~\ref{th:two} gives the exact formula.
Theorem~\ref{th:curves} shows that these comparisons,
monotonicity and the elementary range and saturation
conditions are the only restrictions. One sign sequence
per curve suffices. This allows a jump at zero even though
for each fixed limiting profile of the weight the optimal
score is continuous from the right there.
We calculate the value at zero in Section~\ref{sec:zero}.

A separate question is how well one continuous observation
can work for every weight. Theorem~\ref{th:cost} gives the
sharp additive loss. We end with the exact curves for
Liouville, a product of four Liouville signs and the
M\"obius function. In one optimal system the same point
suffices for all three weights, for both ordinary averages
and suitable harmonic windows.

\subsect{Two construction problems}
We first need a compact space in which every point has
convergent averages. For binary detection it suffices to
approximate words with few edits. We use Bishop's upcrossing
inequality, writing each word backwards so that a nondefault
letter certifies control of the averages to its right.
For exact isomorphisms we encode a point by multiplying
its coordinates by positive radii. The strong variation
inequality of Le Merdy and Xu gives a contractive equation
for the radii. We will also have to rule out extra entropy
in the closure.

The second problem is common to both constructions. The
presence of a measured copy of a partner gives no point
that works with the \emph{given} weight. We enlarge the
space, retaining convergence of every continuous average
and respecting an entropy bound. The order of the choices
is important. The enlarged space is chosen before the
weight. A single point of that space then realizes the
desired joining along a subsequence of the given prefixes.

\subsection{Relation to earlier work}

Fan, Fan, Ryzhikov and Shen proved Bohr chaos in the
presence of a horseshoe and excluded it for uniquely
ergodic systems \cite[Theorems~1.1 and~1.3]{FFRS}.
Hou, Lin and Tian treat semi-horseshoes \cite[Theorem~A]{HLT}.
Tal constructed a minimal Bohr chaotic system and proved
that a Bohr chaotic system must have a continuum of ergodic
measures \cite{Tal}. Universality questions for systems with
specification are studied, for example, in \cite{QS,Bur}.
Measure universality below means realization up to
isomorphism. One also encounters the stronger requirement
that the realizing measure have full support.

The distinction between a single measure and a family of
measures matters here. Hansel's uniform models \cite{Hansel}
and the pure models of Downarowicz and Weiss \cite{DWpure}
address a given measured system. A model for one mixture
need only account for almost every component of that mixture.
We require simultaneous realization of every law in a class.
For the terminology of pointwise ergodicity, which requires
ergodic limits at every point, see Katznelson and Weiss
\cite{KW} and Downarowicz and Weiss \cite{DW}. Our convergence
condition allows mixtures. Downarowicz and Serafin
\cite{DS} provide the universal systems for entropy intervals
that we will use as inputs.

Conze, Downarowicz and Serafin \cite[Theorem~4.2]{CDS}
relate weak correlation with a sequence generic for an
ergodic measure to correlation between measures. They
subtract the product of the means. We use the uncentered
product as in the definition of Bohr chaos. The lifting theorem of
Downarowicz and Weiss \cite{DWL} treats an ergodic partner
in a system with weak specification. Downarowicz
\cite[Theorem~1.4]{D} extends it to F{\o}lner sequences.
We keep ordinary prefixes and also retain relative time.
We allow any invariant partner, including a nonergodic one,
and require all points of the resulting space to be generic.
Our sampling argument uses the window calculation
of \cite[Lemma~5.1]{Normal}. The prescription in
\cite[Theorem~2.1]{Models} constructs a strictly
ergodic model for given test points.

G\'orska, Lema\'nczyk and de la Rue characterize orthogonality
to all uniquely ergodic systems \cite[Theorem~C and
Proposition~D]{GLR}. Their analysis includes a criterion
by self-joinings with independence on invariant factors
and a description by permutations \cite[Section~8]{GLR}.
Here the factor we keep track of is relative time, even
when it gives much less information than the invariant
factor. We obtain scores by transport within and between
time intervals. For universality and stronger forms of
orthogonality involving changes of orbit see
\cite{ADKL}. For the Hardy field phase in~\eqref{eq:escape}
the results of Frantzikinakis \cite[Theorem~1.1(ii),
Corollaries~1.2--1.3]{Fr} include its Furstenberg systems and
orthogonality of $\exp(2\pi i n\log n)$ to ergodic sequences.
The fixed marginal at relative time will let us handle
arbitrary generic partners.

%% file: time.tex
\section{The law at relative time}\label{sec:time}

Use $S$ for a left shift and also for the second transformation
in a pair of systems. All probabilities are Borel. Write
$\cP(Y)$ for the space of probabilities on a compact metric
space $Y$, with its weak topology, and $\cM_S(Y)$ for the
invariant ones. A joining is an invariant probability on a
product with the prescribed marginals.

For $z\in Z$ in a system $(Z,T)$ define
\[
 P_N(z)=\frac1N\sum_{0\le n<N}\delta_{(n/N,T^nz)},\qquad
 \Prof=\{\text{subsequential limits of }P_N(z)\}.
\]
We call a member $P$ of this compact set a \emph{profile}
and write $P=\dd t\,\nu_t$, using Lebesgue probability
on $[0,1]$. Use $P_N(z,x)$ for the same construction keeping
both $T^nz$ and $S^nx$ at time $n/N$. We often suppress
variables in a disintegration, as in $\dd t\,\nu_t$.

\begin{lem}\label{lem:time}
Every profile is invariant under $\id\times T$.
In particular $\nu_t$ is invariant for almost all $t$.
If $x$ is generic for $\kappa$ then $P_N(x)$ converges
to $\dd t\,\kappa$. Thus every limit of $P_N(z,x)$ has
the form
\begin{equation}\label{eq:profile}
           \Gamma=\dd t\,\theta_t,\qquad
           \theta_t\in J(\nu_t,\kappa)\quad\text{a.e.},
\end{equation}
where $J$ denotes the set of joinings and
$\dd t\,\nu_t\in\Prof$.
\end{lem}

\begin{proof}
Shifting by one changes relative time by $1/N$ and leaves
two end terms in a difference of sums. Use uniform
continuity and disintegrate, testing invariance on a
countable dense family. If $x$ is generic, on each interval
$[u,v)\subset [0,1]$ the sum of $f(S^nx)$ over $uN\le n<vN$,
divided by $N$, tends to $(v-u)\int f\,\dd\kappa$ by
subtracting prefixes. Approximate continuous functions of
time by step functions. Applying both arguments to $(z,x)$
proves the last assertion.
\end{proof}

Call a law satisfying~\eqref{eq:profile} \emph{admissible}
for $P$ and $\kappa$. Equivalently it is invariant under
$\id\times T\times S$ and has marginals $P$ and $\dd t\,\kappa$.
The latter condition concerns the full partner, including its
future and, when available, its past.

\subsect{A description of the score}
Let $A=[-1,1]$, $Y=A^\Z$ and let $z$ be the weight $a$,
extended arbitrarily to the left in $Z=A^\Z$. Changing the
extension has no effect on profiles. For $0\le h\le\infty$ let
\begin{equation}\label{eq:budget}
 L_h(a)=\sup_{\Gamma}\int z'_0 y_0\,\dd\Gamma(t,z',y),
\end{equation}
where $\Gamma$ ranges over admissible laws for some
$P\in\Prof$ and some $\kappa\in\cM_S(Y)$ whose ergodic
components almost surely have entropy at most $h$. Changing
all signs in the second process permits taking an absolute
value in~\eqref{eq:budget}. Write $b_h(P)$ for the same
supremum with $P$ fixed. This last definition makes sense
for any invariant $P$ on $[0,1]\times Z$ with Lebesgue time
marginal, whether or not $P$ comes from the given input.

\begin{prop}\label{prop:budget}
We have $\V_h(a)\le L_h(a)$. At $h=\infty$ the latter
supremum is a maximum. At every budget one may restrict to
$Y=\{-1,1\}^{\Z}$, also for $b_h(P)$.
\end{prop}

\begin{proof}
Take a subsequence at which the absolute correlation
approaches the upper limit in~\eqref{eq:cor}. Use the
bilateral name of the observation, filling in negative
coordinates arbitrarily for a noninvertible system.
Its empirical law converges. Indeed, the distribution on
any fixed window is determined by that on a forward window
up to a bounded number of end terms. The limiting law
is the natural extension of the forward name law, the latter
being a factor of the generic point's limiting system.
Ergodic decomposition respects factors, and natural extension
preserves entropy on each ergodic component. Thus the
variational principle gives the required bound component
by component. Apply Lemma~\ref{lem:time} after passing to
a further subsequence. We use here the usual entropy and
decomposition facts as in \cite{Walters}.

Without an entropy restriction the joining conditions define
a compact set. Adjoin a single independent $U$ uniform on
$[-1,1]$, fixed by the transformation. The process
$\sgn(y_i-U)$ is still independent of time and has conditional
expectation $y_i$ given the original variables. This
replacement preserves the score. For the componentwise
entropy condition, first decompose the original partner
into ergodic measures and fix the threshold. The resulting
sign law is a factor of each such component at that threshold.
Integrating these ergodic laws proves the assertion.
\end{proof}

Sections~\ref{sec:universal} and \ref{sec:zero} prove the
reverse inequality in Proposition~\ref{prop:budget} at
positive and zero budgets, respectively. For unbounded entropy a
direct argument is given in Section~\ref{sec:binary}.
If $z$ itself is generic for $\nu$, then
\begin{equation}\label{eq:generic}
   \B(a)=L_\infty(a)=\int |z'_0|\,\dd\nu .
\end{equation}
Indeed the upper bound follows from $|y_0|\le1$. On the
given orbit approximate the sign by the continuous functions
$r\mapsto r/\max(\eps,|r|)$, losing at most $\eps$ in
the product. This avoids any assumption on the mass of
a discontinuity.

%% file: blocks.tex
\section{Two finite tests on blocks}\label{sec:blocks}

A partner with a common law across time intervals leads to
one optimization with many marginals. If only vanishing
matters, pairwise comparisons suffice.

\subsection{Two time intervals and a common partner}

For two words $u,v\in A^k$ let
$\langle u,v\rangle_k=k^{-1}\sum_{i=0}^{k-1}u_i v_i$.
For laws on such words put
\[
 J_k(\mu,\rho)=
   \max_{\pi\in\Pi(\mu,\rho)}\int\langle u,v\rangle_k\,\dd\pi,
\]
where $\Pi$ consists of all couplings, with no invariance
condition. The passage from block transport to an invariant
joining is classical for fixed marginal laws. See
\cite{GNS} and, for finite alphabets and ergodic marginals,
\cite[Proposition~2]{OMN}. We give the argument below for
arbitrary invariant laws, optimizing also over a common
marginal as the time partition is refined. For uniform lists of the same size one may use a
permutation, by the doubly stochastic matrix theorem.
With signs, $J_k$ is one minus twice the least expected
normalized Hamming distance.

Consider first two lists of sign words, with empirical laws
$\mu_1,\mu_2$. If a common sign word $v$ compares with
$u_1,u_2$, the largest possible value of
$\langle (u_1+u_2)/2,v\rangle_k$ is the fraction of sites
where $u_1,u_2$ agree. Thus the best average comparison with
a common law is $(1+J_k(\mu_1,\mu_2))/2$. Indeed one can
glue any two comparisons over the common word. Conversely
take an optimal pairing of the two lists, and use the
sign of their sum as the common word. In the example of
opposite constant words this is zero, although each list
separately admits a perfect match.

For any $m$ laws $\mu_r$ on $A^k$, $0\le r<m$, put
\begin{align}
 b(\mu_0,\ldots,\mu_{m-1})
   &=\max_{\eta\in\cP(\{-1,1\}^k)}
                    \frac1m\sum_r J_k(\mu_r,\eta),\label{eq:b}\\
 d(\mu_0,\ldots,\mu_{m-1})
   &=\frac1{m^2}\sum_{r,s} J_k(\mu_r,\mu_s).\label{eq:d}
\end{align}
The first optimization is a finite linear program for
finite data. Both $\eta$ and the transport plans are variables,
with linear constraints identifying their second marginals.
The second calculation needs only pairs of lists.

\begin{lem}\label{lem:bd}
For every list as above, $0\le b\le1$ and
\[
                             b^2\le d\le b.
\]
\end{lem}

\begin{proof}
An independent fair sign partner gives zero. For a fixed
$s$, use $\mu_s$ as common law after turning a word $v$
into a sign word with conditional mean $v$, as in
Proposition~\ref{prop:budget}. This gives
$m^{-1}\sum_r J_k(\mu_r,\mu_s)\le b$. Average over $s$.

For the other inequality, join optimal plans in~\eqref{eq:b}
over their common sign word, obtaining a random tuple
$(U_0,\ldots,U_{m-1},V)$. For instance, conditionally on
$V$, take the $U_r$ independent. Write $\overline U$ for
their arithmetic mean. Each pair of words is an admissible
coupling, including the diagonal pairs. Hence
\[
 b^2=(\E\langle\overline U,V\rangle_k)^2
       \le\E\langle\overline U,\overline U\rangle_k
       \le d .
\]
In fact $b$ is the largest expected average absolute entry of
$\overline U$ over couplings of the $m$ laws, since one may
take $V$ to be its coordinatewise sign.
\end{proof}

\subsection{Limits of the two tests}

Set $k=m=2^j$. For $N\ge k$ divide the starts $0\le n<N$
by the relative-time intervals
$I_r=[r/k,(r+1)/k)$, including $1$ in the last interval.
Let $\mu_r$ be the uniform law, with multiplicities, on
\[
                     (a_n,\ldots,a_{n+k-1}),\quad n/N\in I_r .
\]
Fill in any entries beyond the prefix by zeros. Denote the
results of~\eqref{eq:b} and~\eqref{eq:d} by $b_{j,N}$ and
$d_{j,N}$.

\begin{thm}[Block formula]\label{th:blocks}
For any real weight with $|a_n|\le1$,
\begin{equation}\label{eq:block}
 \B(a)=\lim_{j\to\infty}\limsup_{N\to\infty} b_{j,N},
 \qquad
 \D(a):=\lim_{j\to\infty}\limsup_{N\to\infty}d_{j,N}
 \quad\text{exists}.
\end{equation}
In particular $\B(a)^2\le\D(a)\le\B(a)$. The condition
$\D(a)=0$ is equivalent to orthogonality to every generic
point under every continuous observation.
\end{thm}

We prove the formulas with $L_\infty$ in place of $\B$.
The equality $L_\infty=\B$ is proved independently in
Section~\ref{sec:binary}. No rate of growth of $j$ in $N$
is implicit in~\eqref{eq:block}.

\begin{proof}
For a profile $P$ use as $\mu_r$ the law of the length-$k$
word at zero given $t\in I_r$. Call the resulting quantities
$b_j(P),d_j(P)$. For fixed $j$ these are continuous on the
space of profiles. The boundaries of the intervals are null,
and optimal transport values for continuous costs on compact
spaces are continuous in the two marginal laws. To see the
latter assertion, couple each old marginal with its perturbation
so that mean distance tends to zero, and glue the couplings to
an optimal plan. Such small-distance couplings follow by matching
on finite small-diameter partitions with null boundaries.
The reverse estimate follows by compactness of the plans.
Maximizing over the compact set of common laws preserves
continuity. The same argument shows convergence to $b_j(P)$
and $d_j(P)$ whenever $P_N(z)\to P$. Only $k-1$ starts can
be affected by the final padding.

For fixed $P$ both quantities decrease weakly with $j$.
Split each plan for length $2k$ into its first and last
$k$ coordinates and average the two projected plans.
By stationarity the two projected marginals of an input
in a given interval agree. In~\eqref{eq:b} the new partner
law is the average of the two projections of the old partner
law and remains common. Merge adjacent time intervals by
averaging the plans, doing so in both indices in~\eqref{eq:d}.
This gives admissible plans at level $j$ with the original
average score. The maxima over $\Prof$ therefore decrease
to the maxima of the pointwise limits, by taking a convergent
subsequence of maximizing profiles and testing at every fixed
earlier level. These maxima are precisely the iterated limits
in~\eqref{eq:block}.

\subsect{Identification for a fixed profile}
Write $b(P),d(P)$ for the decreasing limits. We claim that
$b(P)$ is the maximum in~\eqref{eq:budget} at this $P$ with
no entropy restriction, so $b(P)=b_\infty(P)$. The
identification and the decrease in $j$ hold for every
invariant $P$ with Lebesgue time marginal. Use sign partners. Projecting any
admissible law to the time intervals and the words gives
plans of the same average score by invariance. Conversely,
take optimal plans for $b_j(P)$. Choose a uniform time
interval, draw the two words, restore $(t,z')$ by its law
under $P$ conditional on that interval and first word, and
extend the sign word periodically in both directions.
Average the resulting law over the first $k$ simultaneous
shifts, keeping time fixed. This leaves $P$ unchanged and
gives score $b_j(P)$ at site zero. The partner remains
independent of the interval index. In any limit as
$j\to\infty$ it is independent of $t$, since the intervals
have diameter $1/k$. The law is invariant by cancellation
of end terms. This proves the claim.

There is a useful analogous description of $d(P)$. On
$(t,z',s,z'')$ maximize $\E(z'_0 z''_0)$ over invariant
laws under simultaneous shifts, fixing both times, with
\begin{equation}\label{eq:pair}
  \cL(t,z',s)=P(\dd t,\dd z')\,\dd s,\qquad
  \cL(t,s,z'')=\dd t\,P(\dd s,\dd z'').
\end{equation}
Here $\cL$ denotes law. The maximum is $d(P)$. Indeed, draw
the two interval indices independently and uniformly, use
the corresponding optimal plan in~\eqref{eq:d}, and restore
each time and process from its own interval and word.
Each restored pair has law $P$ independently of the other
interval index. Averaging the first $k$ shifts preserves
these assertions and yields the desired score. Passing to
a limit gives~\eqref{eq:pair}, and projection gives the
converse. This proves both identifications. Apply
Lemma~\ref{lem:bd} to finish.
\end{proof}

The independence in~\eqref{eq:pair} specifies more than
independence of $t$ and $s$. Given both times, the two
processes must have laws $\nu_t$ and $\nu_s$. They may
be coupled differently for different pairs of times.

%% file: phase.tex
\section{An invisible weight and the sharp region}\label{sec:phase}

A measured copy of a circle rotation supplies a matching
eigenfunction for its basic frequency. In~\eqref{eq:escape} the
local angle changes with relative time. A generic partner
has just one law, and hence only countably many eigenvalues
to use against this continuum of angles.

Write $\T=\R/\Z$ and $e(v)=\exp(2\pi i v)$. Fix an irrational
$\alpha$. Along any subsequence with $\log N\bmod 1\to c$,
put
\[
                       \beta_t=c+1+\log t\bmod1,\qquad t>0.
\]
\begin{lem}\label{lem:angle}
The profile of the process with letters
$(n\alpha,n\log n)\bmod 1$ along this subsequence is
$\dd t$ times the process of the torus rotation by
$(\alpha,\beta_t)$ starting in Haar measure, conditionally on $t$.
The assertion holds after observing the letters by any
bounded function with a Haar-null discontinuity set.
\end{lem}
\begin{proof}
The first increment of $n\log n$ is
$1+\log n+O(1/n)$. For $n/N\ge\epsilon$ its class on the
circle converges uniformly to $\beta_{n/N}$.
In every profile the consecutive letters thus satisfy the
rotation rule at time $t$. One may first test the distance
from the rule on compact time intervals away from zero,
then use the Lebesgue time marginal. By invariance the
same rule holds at each site. For almost every $t$, the
numbers $1,\alpha,\beta_t$ are rationally independent,
since the exceptional set is countable. Haar is the only
invariant law of the initial letter, as follows by testing
characters. This identifies the whole name law. Discontinuities
of any finite observed block have probability zero by the
marginals. This suffices for weak convergence of the observed
profiles.
\end{proof}

\begin{prop}\label{prop:sharp}
The signs~\eqref{eq:escape} are orthogonal to every generic
point with any continuous observation. Moreover every
pair $(B,D)$ with $0\le B\le1$ and $B^2\le D\le B$ occurs
as $(\B(a),\D(a))$ for a sequence of signs.
\end{prop}
\begin{proof}
Let $F:\T^2\to\{-1,1\}$ satisfy the regularity condition
of Lemma~\ref{lem:angle}, put $a_n=F(n\alpha,n\log n)$,
and let $G(x)=\int_\T F(x,v)\,\dd v$. We first show
\begin{equation}\label{eq:meanscore}
              L_\infty(a)\le \norm{G}_1,\qquad
              \D(a)=\norm{G}_2^2.
\end{equation}

In any admissible law lift the observed input to the
rotation of Lemma~\ref{lem:angle}, retaining its time.
This means sampling the angle pair from the conditional
law given the time and the two-sided observed name,
independently of the partner given these data.
The conditional laws are equivariant almost surely by
invariance and invertibility of the factor, so the lifted
law is invariant. The conditional partner law at time $t$
is still the fixed $\kappa$.

For a character $e(mx+\ell v)$ with $\ell\ne0$ its
eigenvalue $e(m\alpha+\ell\beta_t)$ avoids the inverses of
the eigenvalues of $\kappa$ for almost every $t$. Indeed
distinct eigenvalues have orthogonal eigenfunctions in
a separable space, and each specified phase has a
countable preimage. Thus the integral of this character
times $y_0$ vanishes at almost every $t$. One can project
the character onto the partner by conditional expectation,
which commutes with the invertible transformations.
Equivalently average the iterates of the product and use
the mean ergodic theorem. By approximation in $L^2$ under
the Haar marginal only $G(x)$ contributes, proving the
first bound. For the signs of $\cos(2\pi v)$ we have $G=0$.

Use the same lifts for~\eqref{eq:pair}, now conditioning on
both $t$ and $s$. Each torus marginal is Haar at almost every
pair. For almost every $(t,s)$ the four numbers
$1,\alpha,\beta_t,\beta_s$ are rationally independent.
Testing products of characters, only those with both
vertical frequencies zero and opposite horizontal frequencies
can contribute. Approximation on each marginal in $L^2$
and Cauchy--Schwarz therefore bound the integral by
$\norm{G}_2^2$. This is attained by using the same horizontal
angle for the two rotations, with independent vertical
angles, all three initial angles being independent uniform
variables independent of the two times. This proves
\eqref{eq:meanscore} for every profile, taking a further
subsequence to fix $c$ when necessary.

Represent the circle by $[0,1)$. For $0\le p,b\le1$ take
\[
          F(x,v)=2\ind_{\{v<(1+b\ind_{\{x<p\}})/2\}}-1 .
\]
Here $G=b\ind_{[0,p)}$, so the constant observation $1$
attains the bound $pb$ by Lemma~\ref{lem:angle}. The
second score is $pb^2$. Given $B>0$, put $p=B^2/D$ and
$b=D/B$. For $B=0$ use~\eqref{eq:escape}.
\end{proof}

For example, $(p,b)=(1,1/2)$ and $(1/2,1)$ both give
$\B=1/2$, with $\D=1/4$ and $1/2$, respectively. In
the first case the bias is shared uniformly across the
horizontal circle. In the second it is concentrated on
half the circle. The pairwise test distinguishes the two.

%% file: crossings.tex
\section{Many words and convergence at every point}\label{sec:cross}

We now construct the partners. A full shift supplies all
possible words, but in any closed subshift containing all of
them there are points with divergent frequencies. We will
allow a small proportion of edits, uniformly in the length.
The same construction will later be used with entire blocks
as letters.

\begin{lem}[Writing from right to left]\label{lem:write}
For every nonempty finite alphabet $D$ and $\eps>0$ there
exists a subshift $U(D,\eps)\subset D^\Z$ with the following
properties.
\begin{enumerate}
\item Every point is generic.
\item Every stationary law on $D^\Z$ has a stationary joining
with a law on $U(D,\eps)$ for which the letters at zero
differ with probability at most $\eps$.
\item For every $l\ge1$, each word of length $l$ can be
changed into a word in the language of $U(D,\eps)$ by
editing at most $\eps l$ letters.
\end{enumerate}
\end{lem}

\begin{proof}
Choose a default letter $d$. Write
$A_n F(y)=n^{-1}\sum_{r=0}^{n-1}F(S^r y)$. Enumerate as
$(F_m,a_m,b_m)_{m\ge1}$ all triples consisting of the
indicator of a forward word at the origin and two rational
numbers $0<a_m<b_m<1$. An upcrossing list of size $l$
consists of $2l$ strictly increasing lengths at which the
averages are alternately less than $a_m$ and greater than
$b_m$, starting below. Write $C_m(y)$ for the supremum of
the sizes.

Bishop's inequality \cite{Bishop}, in the form stated in
\cite[Section~4]{AGT}, gives, for every stationary $\rho$,
\begin{equation}\label{eq:Bishop}
  \int C_m\,\dd\rho
      \le\frac{\int (F_m-a_m)_+\,\dd\rho}{b_m-a_m}
      \le\frac1{b_m-a_m}.
\end{equation}
Choose positive integers $K_m$ with
$1/(K_m(b_m-a_m))\le\eps 2^{-m}$. Impose at every
$i\in\Z$ the condition
\begin{equation}\label{eq:triggers}
    y_i\ne d\quad\Longrightarrow\quad
          C_m(S^{i+1}y)\le K_m\quad\text{for every }m .
\end{equation}
A violation has a finite witness. This defines a closed
subshift. A single nondefault letter in the future implies
convergence of all forward word frequencies from the next
site, hence at the origin. Otherwise the future is constant.
Bilateral cylinders are handled by a fixed change of origin.

The one-site delay in~\eqref{eq:triggers} lets us write
the output without testing the letter we are about to
choose. For a cutoff $l$, use only $m\le l$ and crossing
lengths at most $l$. Given an input $x$, require $y_i=x_i$
if these tests at $i+1$ succeed and $y_i=d$ otherwise.
For any finite interval choose the future beyond it arbitrarily
and solve the constraints inside from right to left.
Compactness gives a solution on the entire line. This
finite-test relation on $(x,y)$ is closed, shift invariant
and projects onto all inputs.

Lift the given input law to the relation and then average
its shifts to obtain an invariant lift. For the first lifting
step, approximate the input law by finitely supported
probabilities and take a limit of lifts. The resulting
stationary output law, whatever it is, satisfies~\eqref{eq:Bishop}.
A discrepancy at zero requires failure of a test at site one.
The union bound and~\eqref{eq:Bishop} give discrepancy
probability at most $\eps$. Pass to a limit of the joinings
as $l$ tends to infinity. Every fixed finite violation of
\eqref{eq:triggers} is excluded eventually. This proves
the second assertion.

For the last assertion take the input law uniform on the
orbit of the repeated word. Condition on the phase at which
the given word starts. Over $l$ consecutive sites the
conditional expected number of errors is at most $\eps l$,
because these sites cycle through every distinct input phase
equally often and the joining is stationary. Some output
word therefore works.
\end{proof}

For $D=\{-1,1\}$ and $\eps<1/2$ the last conclusion gives
\[
   \htop(U(D,\eps))\ \ge\
     \log 2+\eps\log\eps+(1-\eps)\log(1-\eps)
\]
by covering the binary cube with Hamming balls. There is no
claim of a single choice of such approximants, compatible
as the input word grows. In fact a sign sequence orthogonal
to every generic point precludes this for $\eps<1/2$.

%% file: lifting.tex
\section{Realizing all admissible joinings}\label{sec:lift}

Here is the step that passes from laws to points. The
partner system to which it applies may carry arbitrarily
many invariant measures. There is no assumption on the
empirical behavior of the prescribed first point.

\begin{thm}[Lifting at relative time]\label{th:lift}
Let $W\subset K^\Z$ be a nonempty subshift on a compact
metric alphabet, and suppose every point of $W$ is generic.
Let $0<h\le\infty$ and $\htop(W)\le h$. There is a subshift
$X$ on the same alphabet containing $W$, with $\htop(X)\le h$
and every point generic, with the following property.

Fix $\kappa\in\cM_S(W)$ and any countable list of systems
$(Z,T)$, points $z\in Z$ and infinite sets of lengths
$\cA\subset\N$. There is a single $x\in X$ generic for
$\kappa$ such that for each entry the limits of $P_N(z,x)$
along subsequences of $\cA$ are exactly the admissible
laws for $\kappa$ and profiles of $z$ along $\cA$.
\end{thm}

An admissible law supported on $W$ is viewed here as a law
with second process in $X$. Necessity follows from
Lemma~\ref{lem:time}, since the marginal $\kappa$ is
supported on $W$.

\subsection{How long should a piece be?}

Fix a large rank $j$ for the moment. Pieces will have a
fixed length $p_j$, large enough to evaluate the first $j$
tests on the partner. Many consecutive pieces will form one interval.
We want the joining averaged over the associated range
of relative times. The partner marginal on the interval
is therefore known, even though typical
individual pieces may look nothing like this marginal.
For example, a joining may ask for equal amounts of two
distinct fixed points, each piece following just one of them.

There are two convergence problems. A prefix can stop
inside an interval. We keep each interval short compared with
its starting index by waiting through a periodic portion of
length about $N/j$, then using lengths about $N/j^2$ for
the time intervals. Also, the closure can contain points observed
from the middle of time intervals of unbounded length at a
\emph{fixed} rank. There a small fractional error would
persist forever. We use Lemma~\ref{lem:write} on the list
of pieces in each time interval to ensure actual convergence in
this case.

\subsect{Sampling pieces}
The following form of \cite[Lemma~5.1]{Normal} explains
why the alignment of the pieces with the prescribed point
is immaterial. We include the proof.
\begin{lem}\label{lem:sample}
Suppose $I$ runs through intervals of consecutive indices
of length $H\to\infty$, each divisible in length by a fixed
$p$. Assume that $T^i z$ for $i\in I$ has limiting empirical
law $\nu$. For any invariant joining $\theta$ of $\nu$
with a law on $W$, split each $I$ from its left endpoint
into consecutive pieces of length $p$. On a piece starting
at $a$ one can take $w_{a+r}=S^r w_a$, $0\le r<p$, with
$w_a\in W$, such that
\[
        \frac1H\sum_{i\in I}F(T^i z,w_i)
                         \ \ra\ \int F\,\dd\theta
\]
simultaneously for any fixed finite list of continuous real
tests $F$ on $Z\times W$.
\end{lem}
\begin{proof}
Normalize the tests by one. Take a window length $k>2p$.
Use a finite Borel partition of $Z$ with $\nu$-null
boundaries so fine that $F(T^r z',w)$ varies by at most
$\eps$ within each cell for $0\le r<k$ and fixed $w$.
For each piece independently choose $u$ uniformly in
$\{0,\ldots,k-p\}$. If the window of length $k$ at $b=a-u$
lies in $I$ and the cell of $T^bz$ has positive measure,
sample $(Z',Y')$ under $\theta$ given $Z'$ in this cell
and take $w_a=S^uY'$. In all other cases use an arbitrary
piece of a point in $W$.

Group the expected contributions by $b$. A complete window
with a positive cell receives each piece contained in it
with coefficient $1/(H(k-p+1))$ per site. Replacing $T^{b+r}z$
by $T^r Z'$ costs at most $\eps$ on average. The pieces
omit fewer than $2p$ sites of the window. Completing the
window and replacing $k-p+1$ by $k$ cost $O(p/k)$.
Partial windows and missing starts at the ends cost
$O(k/H)$. Starts with null cells have frequency $o(1)$
and total coefficient at most twice that frequency.
Thus up to these errors the expected result is the
empirical mean over $b\in I$ of
\[
    \E_\theta\left[
       \frac1k\sum_{r<k} F(T^r Z',S^rY')
          \,\middle|\, Z'\text{ in the cell of }T^bz\right]
\]
with zero on null cells. This tends to $\int F\,\dd\theta$
by convergence on cells and invariance. By independence
of the pieces each variance is at most $p/H$. First take
$k/p$ large and $\eps$ small, then $H$ large. The sum
of the squared deviations for a finite list has small
expectation. Minimizing the maximum error at each $H$
proves the lemma.
\end{proof}

\subsection{A finite alphabet for each rank}

Fix $d\in K$ and a sequence $(f_m)_{m\ge1}$ of real
continuous cylinder functions dense in the unit ball
of $C(K^\Z,\R)$, each bounded by one. At rank $j\ge2$
fix a positive tolerance $\tau_j\le1/j$ so small that
changing letters by at most $\tau_j$ in the window of any
of $f_1,\ldots,f_j$ changes the value by at most $1/j$.
Include site zero in all windows and denote their largest
length by $l_j$. Let
\[
  q_j\ge j^2,\quad l_j\le q_j/j,\qquad
  r_j=\lceil q_j/j\rceil,\qquad p_j=q_j+r_j .
\]
Take a finite $\tau_j$-net of the $q_j$-words of $W$ in
maximum distance, with centers among those words. Append
$r_j$ copies of $d$ to each center. These $p_j$-words
constitute the alphabet $D_j$. Choose $q_j$ large enough that
\begin{equation}\label{eq:budgetblocks}
                      \log |D_j|\le h p_j .
\end{equation}
For finite $h>0$ a maximal separated set of $q$-words
at this precision has log cardinality at most
$q(h+h/(2j))$ for large $q$, by topological entropy
applied to the zeroth coordinate. The appended letters
absorb the excess. The case $h=\infty$ is immediate.

Choose an integer $M_j\ge j|D_j|$ and set $P_j=M_jp_j$.
For any $\kappa\in\cM_S(W)$ there is a periodic repetition
of $M_j$ letters of $D_j$, expanded into $K$, for which
the first $j$ test averages differ by at most $20/j$
from $\kappa(f_m)=\int f_m\,\dd\kappa$. Indeed, round
the distribution of a $q_j$-word under $\kappa$ to the
net, resolving ties in order. Approximate its masses by
multiples of $1/M_j$ with total absolute error at most
$2|D_j|/M_j$. Use these multiplicities in any order.
The comparison with the original stationary averages costs
at most $1/j$ on interior tests, plus at most
$2(r_j+2l_j)/p_j$ for padding and window ends, in
addition to the rounding error. This argument uses
stationarity of the mixture itself.

\subsection{The subshift}

An infinite forward name is constructed in ranks $j=2,3,\ldots$
with one fixed $\kappa\in\cM_S(W)$ throughout. Extend it by
$d$ at negative sites. Write $[e,N)$ for the current rank,
where $e=0$ at rank two and otherwise $e$ is the previous
right endpoint. Require
\begin{equation}\label{eq:times}
   N\ge j^2(e+1),\qquad N\ge j^4p_j,\qquad
   N\ge (j+1)^2P_{j+1}.
\end{equation}
Put
\[
 H=p_j\left\lfloor\frac N{j^2p_j}\right\rfloor,\qquad
 b=N-j(j-1)H,\qquad \frac Nj\le b\le\frac Nj+j^2p_j .
\]
In particular $b>e$. Use the following two rules.
\begin{enumerate}
\item Fill $[e,b)$ with an initial segment of a periodic
repetition as above, with period $P_j$ and test errors at
most $20/j$ on the period.
\item Split $[b,N)$ into $j(j-1)$ time intervals of length $H$.
In each put the expansion of a word from the language of
$U(D_j,j^{-2})$ in Lemma~\ref{lem:write}. Require the
average of each of the first $j$ tests to be within
$100/j$ of $\kappa(f_m)$ on the time interval. Here count only
windows contained in the time interval and divide by $H$.
\end{enumerate}
All alphabet data, lengths $p_j,P_j$ and subshifts $U$
are fixed before choosing $\kappa$. The choices of the
finite endpoints $N$ are free subject to the requirements.
Let $X$ be the union of $W$ and the closure of all shifts
of all names satisfying these rules. We verify existence
for the prescribed tasks below.

\subsection{Every point is generic}

First take a name with all ranks finite. Fix a test $f_m$.
For $j\ge\max(m,3)$ and $e\le n\le N$, the discrepancy
of the sum on $[e,n)$ from $(n-e)\kappa(f_m)$ is
$O(n/j)$. On the periodic part the last incomplete period
costs at most $2P_j\le 2e/j^2$ by the preceding choice of
endpoint. For the end windows allow also $O(l_j)$.
In the second part each complete time interval costs at most
$100H/j+O(l_j)$. A last partial time interval costs at most
$2H\le 2b/j$. The extra cost per complete interval is absorbed since
$l_j/H\le 1/j$ by~\eqref{eq:times}. These estimates give
the asserted bound independently of the number of periods. At $N$ the entire
past before $e$ has weight at most $1/j^2$. Hence the
means converge at rank ends. At intermediate indices use
the estimate just proved and convergence at the preceding
end. Density gives the law $\kappa$.

We detail the limits of shifts, since convergence at the
centers of a construction alone is insufficient. A sequence
of origins tending to $-\infty$ in the constant part gives
the constant name. Origins at bounded distance to its right
edge reduce to fixed shifts. For other origins, pass to
subsequences in the following cases.

\subsect{Ranks tending to infinity at the origin}
Every later center word from $W$ and every run of padding has
length tending to infinity. A truncated periodic repetition
can cut a piece at $b$. These exceptional cuts are separated
from one another by distances tending to infinity by
\eqref{eq:times}. More explicitly, on a fixed window far out
in rank, ordinary boundaries of $q_j$-words and padding
are separated by at least $\min(q_j,r_j)$ on either side
of the possible cut. Consecutive exceptional cuts have at
least $j(j-1)H$ intervening sites from the earlier rank,
up to a boundary site. Consequently there are only boundedly
many boundaries on the limiting positive half-line. To see
this, retain the boundaries by extraction on every finite
window. A fixed window eventually has at most one exceptional
cut and at most one ordinary boundary on either side,
with a uniform bound independent of the window length.
Across a rank end both sides use complete pieces. Thus the
limit has a future tail in $W$ or a constant tail. The
first conclusion follows by compactness of $W$ applied to
longer and longer intervals inside its words.

\subsect{A fixed rank at the origin}
Pass to a subsequence on which the part containing the
origin is fixed, including the time interval index if applicable.
If the remaining length of that part tends to infinity,
the future is periodic or lies in the expansion of
$U(D_j,j^{-2})$ with one of $p_j$ offsets. Indeed the
periodic choices at a fixed rank form a finite list, and
any word in the language of $U$ extends to a bilateral
point of $U$. The same alternatives hold up to a finite
prefix when a subsequent part at a fixed rank is the
first one whose remaining length diverges. If an unbounded
rank endpoint in the original coordinates is reached
within boundedly many sites, the next periodic part has
length tending to infinity by~\eqref{eq:times}. In all
other cases diagonal extraction gives finite stabilized
endpoints and words rank by rank. Extract also a limit of
$\kappa$. The finite tests are closed in that measure, so
the preceding proof for finite ranks applies, up to a
fixed shift. This covers also bounded origins at the
initial edge.

An expansion of $U(D_j,j^{-2})$ has generic points
everywhere by averaging over the $p_j$ offsets, using
genericity in $U$ for the shift of entire pieces. It is a
factor of the constant height $p_j$ tower over $U$ and has
entropy at most $\log |D_j|/p_j$. Alternatively count
at most $p_j |D_j|^{2+\lceil n/p_j\rceil}$ expanded words
of length $n$. Each law obtained above is supported on
$W$, a periodic orbit or such an expansion in the ambient
shift. Every ergodic probability on $X$ has generic points
by the ergodic theorem. Thus~\eqref{eq:budgetblocks} and
the variational principle give $\htop(X)\le h$.

\subsection{Matching the given first point}

Fix $\kappa$, one entry $(Z,T,z,\cA)$ and one target
$\Gamma$ in the statement. Work along a subsequence
$N\in\cA$ giving the required profile $P$. For fixed
$j$ the relative endpoints of the time intervals tend to
the consecutive grid points of mesh $1/j^2$ on $[1/j,1]$.
For a limiting time interval $I$, write $\theta_I$ for
the probability on $Z\times W$ obtained by conditioning
$\Gamma$ on $t\in I$ and forgetting $t$. It is invariant,
its second marginal is $\kappa$ and its first marginal is
the limit of the empirical laws of $T^i z$ on the actual
time interval. This uses the null time boundaries, so it also
allows the rounding in $H$.

Apply Lemma~\ref{lem:sample} on each time interval with $p=p_j$
and law $\theta_I$. Include the first $j$ partner tests
and a finite list of continuous joint tests on
$[0,1]\times Z\times K^\Z$, evaluated at the left endpoint
of $I$ in the time variable. All tests may be bounded by
one. We can achieve errors at most $1/j$ simultaneously
for all sufficiently large $N$ on the subsequence.
The number of time intervals at this rank is fixed.

Write out the pieces, replacing their initial $q_j$-words
by their net centers and filling the ends by $d$. Then
use Lemma~\ref{lem:write} to correct at most a fraction
$j^{-2}$ of the $D_j$-letters in each time interval.
For each of the first $j$ partner tests the change,
including discarded end windows, is bounded by
\[
           \frac1j+\frac{2(r_j+2l_j)}{p_j}+\frac{2}{j^2}.
\]
Indeed outside the padding, window edges and changed pieces,
the centered word describes the sampled orbit to precision
$\tau_j$. This meets the required $100/j$ bound. Each
fixed joint test incurs an error tending to zero with $j$.
To see this first approximate it uniformly by a continuous
test on finitely many partner coordinates, then use the
same window argument and uniform continuity. Freezing time
costs at most the modulus of continuity at $O(j^{-2})$.
The total proportion before the time intervals is $b/N=O(1/j)$.

Choose the new endpoint sufficiently far out to satisfy
\eqref{eq:times} and all these sampling requirements, then
fill in the periodic part. Increasing a dense list of joint
tests gives convergence to the chosen target. For a
countable list of entries, select a countable dense set
of admissible targets for each, and schedule each selected
task infinitely often, increasing the test lists for each
entry. During all tasks $\kappa$ stays fixed. Each set of
subsequential limits is closed, so every requested law is
obtained. This completes the proof of Theorem~\ref{th:lift}.
\hfill$\square$

%% file: binary.tex
\section{One binary coordinate suffices}\label{sec:binary}

We first recover the unrestricted score. Fix a maximizing
law for $L_\infty$ with a sign partner, as given by
Proposition~\ref{prop:budget}. Apply Lemma~\ref{lem:write}
to the law of this partner with error $\eps$. Glue the two
joinings over the entire bilateral partner, using conditional
independence. This preserves invariance, as the common
shift is invertible. It also preserves independence of
relative time and the new partner. Indeed its conditional
law uses only the old partner. The score decreases by at
most $2\eps$. Now apply Theorem~\ref{th:lift} to
$W=U(\{-1,1\},\eps)$ with entropy bound $\log 2$.
The resulting point has correlation at least
$L_\infty(a)-2\eps$ under its coordinate observation.
Consequently
\begin{equation}\label{eq:equal}
               L_\infty(a)=\V_{\log 2}(a)=\B(a).
\end{equation}
This completes Theorem~\ref{th:blocks}. A fixed error does
not yet give Theorem~\ref{th:binary}, since a positive score
can be arbitrarily small.

\subsection{Sparse observations}

Choose $p_0\ge1$ and any positive $\eps_p\to0$.
For each $p\ge p_0$ put
$U_p=U(\{-1,1\},\eps_p)$. Write the letters of a name
in $U_p$ at the multiples of $p$. Put one constant sign
at all remaining positions, allowing either sign. Take all
shifts, then the union over $p\ge p_0$ and its closure,
called $W_*$. For each $p$ the expansion has entropy at
most $(\log 2)/p$, and all points are generic by summing
over the $p$ residues. Limits as $p$ tends to infinity
have at most one exception to a constant sign. Thus every
point of $W_*$ is generic and $\htop(W_*)\le(\log 2)/p_0$,
by the variational principle applied to this countable
union of invariant sets and the constant limits. We can
include both constant names.

\begin{lem}\label{lem:thin}
For each $p\ge p_0$ and every real $|a_n|\le1$, there is
an admissible law over a profile of $a$ and a partner law
on $W_*$ with score at least
\[
                       \frac{\B(a)-2\eps_p}{p}.
\]
\end{lem}

\begin{proof}
In an optimal sign joining for~\eqref{eq:equal}, pass to
the $p$th power and read the sign partner at all multiples
of $p$. This decimated process is stationary and independent
of time. Correct it by Lemma~\ref{lem:write} on $U_p$ as
in the preceding argument. Write the corrected signs at
multiples of $p$ and use a single independent fair sign at
all other sites. We have a law invariant under the $p$th
power. Average its $p$ simultaneous translates to get an
invariant law. The input profile is unchanged, the new
partner remains independent of time, and all translates
except the first have zero contribution to the integral.
The first loses at most $2\eps_p$.
\end{proof}

\subsection{Entropy and mixing}

Two elementary modifications let us demand exact entropy
and mixing. We give details to separate them from the
correlation argument.

\begin{lem}\label{lem:entropy}
For $0<h<\log2$ there is a binary subshift of entropy $h$
with every point generic.
\end{lem}
\begin{proof}
We recall an equal-multiplicity construction of the type
used for strictly ergodic systems \cite{Grill}. Start with
the two one-letter words. Given $M$ words of length $l$
with $(\log M)/l>h$, form words using each exactly $b$
times in any order. The resulting $(Mb)!/(b!)^M$ words
of length $lMb$ have log cardinality per site tending to
$(\log M)/l$ as $b\to\infty$. Choose $b$ sufficiently large
and keep a sublist whose log cardinality per site is
strictly between $h$ and the midpoint of $h$ and the
preceding value. Repeat. Intersect the nested subshifts
of arbitrary concatenations at each rank, allowing all
offsets.

Every retained word occurs in the intersection, by inclusion
in every later word and compactness. Thus along the chosen
lengths the language has log cardinality per site at least
$h$. The limit exists by subadditivity. Counting by
concatenations gives the reverse bound. For each fixed
test word of length $k$, the frequencies in the next
rank agree up to $O(k/l)$ by equal multiplicity and the
bound on crossings of boundaries. Accordingly, all long
intervals in points of the intersection have frequencies
within $O(k/l)$ of one another in the limit, by partition
into next-rank words. Let $l\to\infty$.
\end{proof}

\begin{lem}\label{lem:mix}
If every point of a subshift $X$ on a compact metric
alphabet is generic and $X$ contains a constant name
$d^\Z$, there is a topologically mixing subshift containing
$X$ on the same alphabet with every point generic and
with exactly the same invariant measures.
\end{lem}
\begin{proof}
In a background of $d$'s place finitely many disjoint
words of $X$ with two spacing conditions. The gap between
consecutive words must be at least the square of each
of their lengths. In any interval of length $n$ there
must be at most $1+\sqrt n$ word starts. Take the closure
of these configurations. A single word at a time shows
that it contains $X$. Any two nonempty relatively open
sets have witnesses among the finite configurations,
with membership determined by open requirements on finite
windows. Superpose the configurations at any sufficiently
large separation. An interval meeting both lists of starts
is then long enough for the bound on their total number.
The gap bound also holds. This proves mixing.

Keep markers for covered sites, starts and ends by
subsequence extraction. The bound on the number of starts
passes to every finite interval, and the gap bounds pass
to every pair of consecutive finite words. An infinite
future interval in
one word is a tail of a point of $X$. Otherwise, if the
future meets infinitely many words, discard the first.
The sum of the squared lengths up to the last start before
$N$ is bounded by $N+O(1)$, using the gaps preceding those
words. There are $O(\sqrt N)$ such starts. Cauchy--Schwarz
bounds the total covered length by $O(N^{3/4})$. The
empirical measures then tend to the point mass at $d^\Z$,
by first testing finite windows. Finitely many finite words
give a constant tail. Thus all limiting laws are supported
on $X$. Apply the ergodic theorem and ergodic decomposition
to conclude.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:binary}]
Take $p_0$ with $(\log 2)/p_0\le h$. Unite $W_*$ with
the subshift in Lemma~\ref{lem:entropy}, apply
Theorem~\ref{th:lift} with budget $h$, then
Lemma~\ref{lem:mix}. These operations give entropy exactly
$h$ and retain all points constructed in the lifting step.
By Lemma~\ref{lem:thin}, any positive $\B(a)$ gives a
positive coordinate score, taking $p$ sufficiently large.
Conversely the whole enlarged system has generic points
only. Scaling and taking a real or imaginary coordinate
settle the general case. Apply Proposition~\ref{prop:sharp}
to~\eqref{eq:escape}.
\end{proof}

One may add any finite collection of binary subshifts of
entropy at most $h$ whose points are all generic before
the lifting step. We will use this freedom to obtain an
optimal additive estimate.

%% file: cone.tex
\section{Preserving the measured systems and the entropy}\label{sec:cone}

An edit of small density need not be invertible in measure.
To retain every bit of information, give a letter a positive
radius and shrink it towards a common vertex when its orbit
has large variation. There are two issues. The variation
must control the \emph{encoded} orbit, so the radii must
solve an equation involving themselves. Also, a closed
set containing the encoded points could carry new measures
of larger entropy. We solve the first problem by a contraction
and the second by comparing the radii at two different origins.

\begin{thm}\label{th:cone}
Given a nonempty compact metric system $(B,T)$, there is a
compact metric system $(W,S)$ with the following properties.
\begin{enumerate}
\item Every point of $W$ is generic, and $S$ can be chosen
invertible if $T$ is invertible.
\item One equivariant Borel injection into $W$ is defined
on an invariant Borel part of $B$ of full measure for
every invariant probability.
\item There is an extra fixed point $o$ and an equivariant
Borel decoding $W\setminus\{o\}\to B$ inverting the
injection. For each ergodic probability on $W$ other than
$\delta_o$, the decoding is an isomorphism to its image
system in measure.
\end{enumerate}
In particular $\htop(S)=\htop(T)$.
\end{thm}

Here and below invariance of a subset for a noninvertible
map in a coding assertion means forward invariance. Different
ergodic probabilities may decode to the same law.
The decoding need not extend continuously at the vertex.
A continuous factor of a system having only generic points
would itself have only generic points.

\subsection{A variation constraint at every origin}

Use $I=\Z$ for a homeomorphism and $I=\N_0$ for a general
map. By embedding $B$ in the Hilbert cube $K=[0,1]^\N$
and recording the orbit we may regard $B$ as a closed
space of names in $K^I$. Use positive indices in the cube
and the metric $d_K(a,b)=\sum_{j\ge1}2^{-j}|a_j-b_j|$.
The new alphabet is
\[
 D=\{(r,ra):0\le r\le1,\ a\in K\},\qquad
 d_D((r,u),(s,v))=\tfrac12(|r-s|+d_K(u,v)).
\]
At fixed $a$, changing a radius from $r$ to $s$ costs
at most $|r-s|$. On $D^I$ use a weighted sum of the site
distances with strictly positive weights of sum one.
Write $r_i$ for the radius at site $i$.

Take a countable family of real Lipschitz functions $F_m$
dense in the unit ball of $C(D^I,\R)$, each of norm at most
one and Lipschitz constant $L_m$. Put
$\alpha_m=2^{-m}/(1+L_m)$, $m\ge1$. For sequences indexed
by positive integers set
\[
   V(b)=\sup_{n_0<\cdots<n_k}
       \left(\sum_{j=1}^k |b_{n_j}-b_{n_{j-1}}|^3\right)^{1/3}.
\]
This seminorm ignores additive constants. For a name $y$
define the array and its size by
\begin{align}
 J(y)_{mn}&=A_n F_m(y)-F_m(y),\label{eq:j}\\
 Q(y)&=\sum_m\alpha_m V(J(y)_{m,\cdot}).\label{eq:q}
\end{align}
Here $A_n$ averages from time zero through $n-1$.
The first entry of each row is zero. Let $E$ be the normed
space of arrays with this normalization and finite norm
$\|u\|_E=\sum_m\alpha_m V(u_{m,\cdot})$.

\begin{lem}\label{lem:diff}
The space $E$ is separable. The function $Q$ is lower
semicontinuous with values in $[0,\infty]$, and $J$
is Borel into $E$ where $Q<\infty$. For every fixed
$i,j\in I$ the function
\[
        \Delta_{ij}(y)=\|J(S^iy)-J(S^jy)\|_E
\]
is finite and continuous on the entire ambient space.
The difference is taken entrywise even for arrays of
infinite size.
\end{lem}
\begin{proof}
A row of finite variation has variation tending to zero
on its tails. Otherwise, concatenate disjoint finite lists
witnessing a fixed positive lower bound and sum the cubes.
Thus constant continuation after a large index approximates
a row in variation. Keeping finitely many rows and
rationalizing finite prefixes gives separability. Norms and
distances to fixed arrays are suprema of countably many
continuous expressions in the entries. This proves the
semicontinuity and measurability claims.

For the last assertion, drop the constant terms in each
row when measuring its variation. The differences of
averages at $i$ and $j$ have absolute value at index $n$
at most $\min(2,2|i-j|/n)$ by cancellation.
Since $V(b)\le2\|b\|_{\ell^3}$, truncation to zero after
a large index gives uniform approximation to these
variations, uniformly also in the row. For each fixed
truncation the variation is continuous. The weighted sum
converges uniformly.
\end{proof}

For a small constant $\delta>0$, require that
$y_i=(r_i,r_i a_i)$ for some $a\in B$, and impose
\begin{align}
 r_i\big(1+\delta Q(S^i y)\big)&\le1,\label{eq:rad}\\
 |r_i-r_j|&\le\delta r_i r_j\Delta_{ij}(y)
                         \qquad(i,j\in I).\label{eq:pairrad}
\end{align}
Use $0\cdot\infty=0$. These constraints define $W$.
The name requirement is compact by projection. The left
side of~\eqref{eq:rad} is the supremum obtained from finite
continuous approximations, and~\eqref{eq:pairrad} is closed
by Lemma~\ref{lem:diff}. The constraints are shift invariant.
If one radius vanishes, all vanish by~\eqref{eq:pairrad}.
This is the constant vertex $o$. Otherwise $Q(y)<\infty$,
so every test average converges, since finite variation
implies convergence. Density and extension of continuous
functions from $W$ prove genericity. For $y\ne o$ the
name $a$ is recovered by division.

\subsection{The canonical encoding}

The analytic input is the following estimate with a universal
constant $C_0$, for composition by any probability-preserving
map $R$,
\begin{equation}\label{eq:vbound}
        \left\|V\left(\left(\frac1n\sum_{i<n} f\circ R^i
                                 \right)_{n\ge1}\right)\right\|_2
                         \le C_0\|f\|_2 .
\end{equation}
This is \cite[Theorem~3.1]{LMX} for $p=2$ and $q=3$.
Composition is contractively regular, since it preserves the
$L^2$ norm of a finite maximum of absolute values. Their
$M_n$ uses $n+1$ terms and their variation norm also
includes an initial value, which can be dropped here.
The assertion for averages requires no analyticity.
Fix $\delta$ with $\delta C_0<1$.

We record a calculation that works on any probability
space with such an $R$, invertible when $I=\Z$, and
an equivariant random name $a\in B$. For a measurable
function $s$ into $[0,1]$, write
\[
        Y_s(\omega)_i=
        \big(s(R^i\omega),s(R^i\omega)a_i(\omega)\big).
\]
This is a name in the ambient space, regardless of the
constraints on $W$. For any $s,s'$,
\[
             \|d(Y_s,Y_{s'})\|_2\le\|s-s'\|_2,
\]
by stationarity and the triangle inequality for the weighted
sum of site distances. Equivariance and~\eqref{eq:vbound}
applied first to $F_m\circ Y_s$, then to the difference of
two such functions, give
\begin{align}
 \|Q(Y_s)\|_2&\le C_0,\notag\\
 \big\|\|J(Y_s)-J(Y_{s'})\|_E\big\|_2
   &\le C_0\sum_m\alpha_m L_m\|s-s'\|_2
                 \le C_0\|s-s'\|_2 .\label{eq:arrayLip}
\end{align}
The normalizing constants in~\eqref{eq:j} make no
contribution. These inequalities use no independence of
the radii and the letters.

Now take the original probability space to be $B$ with
any invariant law, $R=T$ and $a$ the original name.
On the closed set of $[0,1]$-valued functions in $L^2$
use the map
\begin{equation}\label{eq:fixed}
                     s\longmapsto(1+\delta Q(Y_s))^{-1}.
\end{equation}
By~\eqref{eq:arrayLip} it is a contraction with constant
at most $\delta C_0$. Its fixed point is positive almost
surely. The associated name satisfies~\eqref{eq:rad} with
equality at every site almost surely. Moreover
\[
  |1/r_i-1/r_j|=\delta|Q(S^iy)-Q(S^jy)|
                                  \le\delta\Delta_{ij}(y).
\]
This explains the comparison constraint. It holds for the
canonical encoding by the reverse triangle inequality, and
it continues to hold in the closed form~\eqref{eq:pairrad}.

The same Borel iterates starting from $s=1$, with value
zero at an infinite denominator, work for every invariant
law. The successive differences have summable $L^2$ norms
and hence are absolutely summable almost everywhere for
each such law. Take the limit where it exists and zero
elsewhere. Restrict to the Borel set where all the iterates
converge at every site, the limiting radii are positive
and the fixed point equalities hold there. This is one
invariant set of full measure for every invariant law.
The coding is Borel, equivariant and injective there,
with division giving the inverse.

\subsection{Recovering the radius under any ergodic law}

The set $W$ was defined by inequalities. An arbitrary
ergodic law on it need not come from equality
in~\eqref{eq:rad}. We now recover a different contractive
equation on each such component.

Let $\mu$ be ergodic on $W$, distinct from $\delta_o$.
Almost surely all radii are positive and $J$ takes values
in $E$. Consider the law of $(J(y),r_0(y))$ in
$E\times[0,1]$. For almost every $y$ the pairs seen on
its forward orbit are dense in the support of this law.
Indeed apply ergodicity to the inverse images of the sets
of positive measure in a countable base and discard those
of measure zero. Hence~\eqref{eq:pairrad} implies
\begin{equation}\label{eq:graph}
                  |s-t|\le\delta\|u-v\|_E
\end{equation}
for any two support points $(u,s),(v,t)$. In particular,
the support is a graph over its projection. Extend the
function to a $\delta$-Lipschitz map $\vp:E\to[0,1]$
by taking the infimum of $s+\delta\|\cdot-u\|_E$ over the
support and truncating. The choice of $\vp$ may depend on
$\mu$.

In~\eqref{eq:arrayLip} take the probability space to be
$(W,\mu)$ with shift $S$ and use the decoded $a=a(y)$.
Then
\[
                           s\longmapsto\vp(J(Y_s))
\]
is a contraction. Here one can assign zero on the null set
where $J(Y_s)$ is outside $E$, by~\eqref{eq:vbound}.
The map has fixed point $r_0$ since $Y_{r_0}=y$
and $r_0=\vp(J(y))$ almost surely. Start the iteration at
one. Every iterate is measurable with respect to the
decoded name, by equivariance. For $I=\N_0$ this uses only
future coordinates. The corresponding subspace of $L^2$
is closed. Hence $r_0$, and by translation all $r_i$,
are measurable in the decoded name modulo null sets.
This proves the isomorphism claim.

The canonical coding gives the lower entropy bound by the
variational principle. The classification of ergodic laws,
including the fixed vertex, gives the upper bound. This
finishes Theorem~\ref{th:cone}.\hfill$\square$

%% file: universal.tex
\section{Universal partners at a prescribed entropy}\label{sec:universal}

We first describe the import needed for the closed endpoint
in Theorem~\ref{th:universal}. The entropy-interval
theorem of Downarowicz and Serafin \cite{DS}, also discussed
in \cite[Introduction]{Bur}, gives, for $0<h<\infty$, a
compact homeomorphism $B_0$ realizing up to isomorphism
all aperiodic ergodic automorphisms of entropy in $[0,h]$
and carrying no ergodic measures of higher entropy.
We use the nondegenerate closed interval $[0,h]$ for
aperiodic invertible systems. One can always take the
natural extension on the invariant core, preserving entropy
and the isomorphism classes of invertible measures.
Adjoin one cycle of each period if necessary, by a disjoint
union in which these cycles shrink to a new fixed point.
The variational principle gives entropy $h$.
For $h=\infty$ take the two-sided shift over the Hilbert
cube. A standard automorphism is coded there by putting an
injective Borel identifier of the point at coordinate zero
and following its orbit on an invariant set of full measure.

\subsect{Accounting for multiplicities}
Put $B=B_0\times[0,1]$ with the identity on the second
coordinate. This does not change topological entropy. We
explain why $B$ realizes every automorphism with the
componentwise bound in Theorem~\ref{th:universal}.
This step permits the use of arbitrary nonergodic partner
laws in~\eqref{eq:budget}. For measurable assembly of
isomorphisms on ergodic components see
\cite[Theorem~2.2 and Proposition~2.3]{ADKL}. Here we
give the selection argument with graph joinings, allowing
the realizing measure on $B_0$ to vary.

Represent the given automorphism by an invariant law $\mu$
on a compact bilateral shift $Y$ as above, and write
$\mu=\int\omega\,\dd\tau(\omega)$ for its ergodic
decomposition. For almost every $\omega$ there is an
invariant probability $\pi_\omega$ on $Y\times B_0$ with
first marginal $\omega$ that gives a graph isomorphism
in both directions. We can choose these probabilities
measurably for the completion of $\tau$. Indeed the relation
on $(\omega,\pi)$ is Borel. In addition to the marginal
and invariance requirements, use
\[
  \inf_{g\in\mathcal G}\int |f(y)-g(b)|^2\,\dd\pi(y,b)=0
                 \qquad(f\in\mathcal F)
\]
and the reverse condition, for countable uniformly dense
families of real continuous functions on the two spaces.
These conditions express mutual measurability modulo $\pi$,
by density and separation of points, equivalently the
graph property. Apply the Jankov--von Neumann selection
theorem \cite[Theorem~18.1]{Kech} on the projection of
the relation.

Choose a Borel injection of the component parameter into
$[0,1]$. Mark each $\pi_\omega$ by that value and integrate.
The first point determines its component almost surely by
the ergodic theorem. On the other side the mark gives the
component. Accordingly the conditional distributions in
both directions are point masses, by disintegration first
over the component. The invariant graph yields the desired
isomorphism. The mark is useful even for a continuum of
copies of the same measured system.

\begin{proof}[Proof of Theorem~\ref{th:universal}]
Apply Theorem~\ref{th:cone} to $B$ to obtain $W$, then
Theorem~\ref{th:lift} with bound $h$. Finally apply
Lemma~\ref{lem:mix}, using the constant vertex of $W$.
The resulting bilateral subshift $X_h$ has all points
generic, contains $W$ and has entropy exactly $h$.
It retains every required measured system. Orthogonality
follows from Proposition~\ref{prop:sharp}.

Take any admissible law in~\eqref{eq:budget}. Move the
partner to $W$ using an isomorphism in measure for its
law $\kappa$, the same map at every relative time.
The law stays admissible for the new partner marginal.
By Theorem~\ref{th:lift} it is a subsequential limit over
the given input $z$ for a point of $X_h$. The original
zeroth letter of the partner is a measurable function on
$W$, bounded by one almost surely. Approximate it in
$L^1$ of the new marginal by continuous functions bounded
by one, and extend them with this bound to $X_h$.
Since $|a_n|\le1$, the resulting scores approach at least
the absolute value of the target integral. Together with
Proposition~\ref{prop:budget} this proves
\begin{equation}\label{eq:full}
           \sup_{x\in X_h,\ \norm f_\infty\le1}\corr(a,x,f)
                       =\V_h(a)=L_h(a).
\end{equation}
\end{proof}

For the negative answer to the universality question alone,
one can avoid the entropy-interval theorem. Apply
Theorem~\ref{th:cone} directly to a full shift on $b\ge2$
symbols. Its entropy is $\log b$ and Krieger's finite
generator theorem \cite{Kri} supplies universality for
aperiodic ergodic automorphisms of strictly smaller entropy.
Finite cycles are present too. For the realization of all
standard endomorphisms with no entropy bound one can
use the one-sided Hilbert cube shift in
Theorem~\ref{th:cone}.

%% file: fixed.tex
\section{The cost of fixing the observation}\label{sec:fixed}

For a real continuous observation $f$ on $(X,S)$ put
\[
                  A_f(a)=\sup_{x\in X}\corr(a,x,f).
\]
We restrict throughout this section to $|a_n|\le1$ and
$\norm f_\infty\le1$. Define
\begin{equation}\label{eq:rate}
 I(x)=\tfrac12\big((1+x)\log(1+x)+(1-x)\log(1-x)\big),
 \qquad C(r)=I^{-1}(\min\{r,\log 2\})
\end{equation}
using $0\le x\le1$, with $0\log 0=0$. This is the
fair-sign rate-distortion curve in correlation coordinates
\cite{Shannon,GNO}. A mismatch fraction $d$ corresponds
to correlation $1-2d$. In particular $C(r)$ is the
largest correlation with independent fair signs at entropy
budget $r$, as we verify below.

\begin{thm}\label{th:cost}
Let $0<h<\log 2$. Then
\begin{equation}\label{eq:regret}
   \inf_{\htop(S)\le h,\ f}
           \sup_a \big(\V_h(a)-A_f(a)\big)=1-C(h).
\end{equation}
The infimum is unchanged if $\V_h$ is replaced by $\B$,
or if the infimum is restricted to the systems and the
coordinate observation of Theorem~\ref{th:binary}.
No system and observation attain the infimum. For every
$\eps>0$ the latter
systems can be chosen to satisfy, simultaneously for all $a$,
\begin{equation}\label{eq:unif}
                   A_f(a)\ge C(h)\B(a)-\eps .
\end{equation}
If all points of $X$ are generic and
$\mathcal F\subset C(X,\R)$ is a nonempty compact family,
then without any entropy restriction,
\begin{equation}\label{eq:nounif}
   \inf_{\substack{a\ne0\\a\ {\rm periodic}}}
       \frac{\sup_{f\in\mathcal F} A_f(a)}{\B(a)}=0.
\end{equation}
\end{thm}

The weights in~\eqref{eq:nounif} can have very small
mean absolute value. In~\eqref{eq:regret}, periodic
\emph{sign} weights already give a strict lower bound
above $1-C(h)$ for each fixed system and observation.

\subsection{A common code for all input words}

\begin{lem}\label{lem:code}
For $0<r<\log2$ and all sufficiently large $k$ there is a
code $Q$ of sign words of length $k$ into a dictionary of
at most $\exp(kr)$ such words with
\begin{equation}\label{eq:code}
    \E_g[g^{-1}Q(gy)]=c_k y\quad\text{for every sign word }y,
                \qquad c_k\ge C(r)-o(1),
\end{equation}
where $g$ is uniform on the group of signed permutations
of the coordinates.
\end{lem}
\begin{proof}
Choose $\lfloor\exp(kr)\rfloor$ independent uniform sign
words and use a word of maximum scalar product, resolving
ties in order. For any $0<x<C(r)$ and fixed input the
probability that one random word has normalized scalar
product at least $x$ is $\exp(-kI(x)+o(k))$ by Stirling's
formula. The chance of finding a match at this level tends
to one. Thus some deterministic dictionary gives
$c_k=\E\langle U,Q(U)\rangle_k\ge C(r)-o(1)$ for a
uniform word $U$, by taking the best dictionary and letting
$x$ increase to $C(r)$.

The vector on the left in~\eqref{eq:code} is equivariant
under the group. At the all-plus input it is fixed by
every permutation, so it is constant. The group is
transitive on sign words and $gy$ is uniform. Taking
a normalized scalar product with $y$ gives exactly $c_k$.
\end{proof}

\begin{proof}[Proof of~\eqref{eq:unif}]
Choose $r<h$, then $k,Q$ as in Lemma~\ref{lem:code}.
For each $g$ take the dictionary of $g^{-1}Q(g\,\cdot)$
as a finite alphabet, apply Lemma~\ref{lem:write} with
error $\delta$, and expand the resulting shift of words to
binary names at all offsets. These finitely many subshifts
have all points generic and entropies at most $r$.
Add them before the lifting step in the proof of
Theorem~\ref{th:binary}.

Start with a maximizing admissible sign law in~\eqref{eq:equal}.
For fixed $g$, under the $k$th power, apply the same
code $g^{-1}Q(g\,\cdot)$ to all length-$k$ blocks aligned
at zero. The sequence of dictionary words is stationary
for the block shift and independent of relative time.
Correct it on this alphabet by the stationary coupling in
Lemma~\ref{lem:write}, gluing over the sequence of words
as in Section~\ref{sec:binary}. Then expand and average
over the $k$ shifts and $g$. The law is admissible.
The correction costs at most $2\delta$ in expected
normalized scalar product per block. Before correction,
\eqref{eq:code} gives exactly $c_k\B(a)$ for this
expectation, using stationarity of the original law.
Thus Theorem~\ref{th:lift} gives
$A_f(a)\ge c_k\B(a)-2\delta$. The system and its coordinate
were fixed before $a$. Let $r$ approach $h$, choose $k$
large and $\delta$ small to conclude.
\end{proof}

\subsection{Why the error cannot be removed}

We recall the entropy argument for fair signs, including
the equality case. The same rigidity is used in
\cite[Proposition~3.1]{Models} for ergodic partners.
Here we will encounter limits that may be mixtures.
Use $H(\cdot)$ for Shannon entropy and $I_{\rm mut}$ for
mutual information.

\begin{lem}\label{lem:fair}
In a stationary joining of independent fair signs $\xi$
and a process $Y$ in $[-1,1]$ of entropy rate at most $h$,
one has $|\E\xi_0 Y_0|\le C(h)$. The inequality is strict
if $0<h<\log 2$.
\end{lem}
\begin{proof}
Change sign if necessary and reduce to a sign process $Y$
by a common independent threshold as in
Proposition~\ref{prop:budget}. The added identity
transformation has entropy zero. Use superscript $k$ for
length-$k$ blocks from zero. Independence of input letters
and subadditivity of conditional entropy give
\[
 nI_{\rm mut}(\xi^k;Y^k)
 \le I_{\rm mut}(\xi^{nk};Y^{nk})\le H(Y^{nk}).
\]
Divide by $n$ and let $n\to\infty$. The first information
per block is at most $kh$. For $t>0$, compare the law of
$\xi^k$ given $Y^k$ to the product channel with entries
$W_t(u\mid v)=e^{tuv}/(2\cosh t)$. The mean relative
entropy is
\[
 I_{\rm mut}(\xi^k;Y^k)+k\log\cosh t-tk\E\xi_0 Y_0.
\]
It is nonnegative. Minimizing $(h+\log\cosh t)/t$ gives
$C(h)$, using $I(\tanh t)=t\tanh t-\log\cosh t$
and taking limits at the endpoints.

For $0<h<\log2$ equality would give zero relative entropy
at the minimizing $t$, for every $k$. Thus sending the law
of $Y^k$ through the product channel gives the uniform input
law. This channel is doubly stochastic and invertible,
with one-site eigenvalues $1,\tanh t$. Hence $Y^k$ is
uniform for every $k$, contradicting its entropy bound.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:cost}]
Take periodic sign weights with laws converging to the fair
independent law, for instance repetitions of longer and longer
prefixes of a generic sequence. Each has $\V_h=\B=1$ by
the periodic orbit itself. For a fixed $(X,S),f$, pass to
a subsequence approaching the upper limit of their scores
$A_f$. For each weight a point and a subsequential empirical
limit give a stationary joining with the periodic law,
attaining the chosen score up to a vanishing error.
By compactness a limit gives a joining with the fair
independent law. Its observed second marginal has entropy at
most $h$ by the variational principle. Lemma~\ref{lem:fair}
makes its absolute score strictly less than $C(h)$. This
proves the asserted strict lower bounds. The reverse
infimum bounds follow from~\eqref{eq:unif} and
$\V_h\le\B\le1$.

Finally, suppose the infimum in~\eqref{eq:nounif} were
at least $c>0$. Test the periodic repetition of each
$w\in[-1,1]^k$. By splitting long sums into periods and
using~\eqref{eq:generic},
\[
    \max_{x\in X,\ f\in\mathcal F}
       \left|\sum_{i<k}w_i f(S^ix)\right|\ge c\sum_{i<k}|w_i|.
\]
By homogeneity this holds for all real $w$. Separation of
convex sets implies that the convex hull of the observed
$k$-words and their negatives contains $[-c,c]^k$.
Choose signs $v_i$ without a Ces\`aro mean. For each $k$
there is a probability on the compact space
$X\times\mathcal F\times\{-1,1\}$ with
$\E[\sigma f(S^ix)]=cv_i$ for $i<k$. A weak limit
along a subsequence has these identities for every $i$.
Dominated convergence gives convergence of the means on
the left since every point is generic. This is impossible
on the right.
\end{proof}

%% file: budgets.tex
\section{Comparing two entropy budgets}\label{sec:budgets}

With freedom to choose the observation, one recovers a
multiplicative comparison for every weight. We determine
the sharp factor even when both budgets are too small for
independent signs. The upper budget is denoted by $H$ in
this section and entropies are in nats.

\begin{thm}\label{th:two}
For $0<H\le\log2$ and $0\le s\le\log2$ put
\begin{equation}\label{eq:two}
        L_H^*(s)=\inf_{t>0}
            \frac{s+\max\{\log\cosh t,\ t-H\}}{t}.
\end{equation}
Then for every real $|a_n|\le1$,
\begin{equation}\label{eq:ratio}
                       \V_s(a)\ge L_H^*(s)\,\V_H(a).
\end{equation}
For each $H$ there are sign weights $a^{(k)}$, generic
for ergodic laws of entropy exactly $H$, with
$\V_H(a^{(k)})=1$ and
for all $s\in[0,\log2]$,
\[
         L_H^*(s)\le \V_s(a^{(k)})
                       \le(1+\delta_k)L_H^*(s),
      \qquad \delta_k=O_H\left(\frac{\log k}k\right).
\]
The laws may be taken to converge weakly to the fair
independent law.
In particular the factor is sharp for each pair of budgets.
\end{thm}

We have $L_H^*(0)=0$, and $L_H^*(s)=1$ for $s\ge H$
by letting $t\to\infty$ and using $s+t-H\ge t$.
For $H=\log2$ the factor is $C(s)$ and
$\V_H=\B$ by~\eqref{eq:equal}. In this case set $r_H=H$. For $H<\log2$ define $t_H$
by $t_H-\log\cosh t_H=H$ and let $r_H=I(\tanh t_H)$.
Then
\begin{equation}\label{eq:piecewise}
 L_H^*(s)=
 \begin{cases}
    C(s),& 0<s\le r_H,\\
    1-(H-s)/t_H,& r_H<s\le H .
 \end{cases}
\end{equation}
Indeed $t-\log\cosh t$ increases from zero to $\log2$,
and $(s+\log\cosh t)/t$ is minimized at $I(\tanh t)=s$
for $0<s<\log2$. Beyond $t_H$ the other branch
$1-(H-s)/t$ is nondecreasing. The line in~\eqref{eq:piecewise}
is tangent to $C$ at $r_H$ since $I'(\tanh t_H)=t_H$.
Equivalently this is the least concave majorant of $C$
on $[0,H]$ with value one at $H$.

For example, at $H=(\log2)/2$,
$t_H=\tfrac12\log(1+\sqrt2)$, $\tanh t_H=\sqrt2-1$
and $r_H\simeq0.0884$. At $s=1/4$ using the upper budget
gives a multiplier of about $0.781$ instead of the
$0.676$ from $C(s)$ alone. These numbers compare two
scores for the same input.

\subsection{The lower bound by keeping part of the partner}

Only $0<s<H$ needs proof. Take any admissible law in~\eqref{eq:budget} at budget $H$.
We can suppose its score nonnegative and use a sign partner
$Y$ by Proposition~\ref{prop:budget}.
Denote the law of $Y$ by $\kappa$.

Choose $0<r<\log2$ and a rational $0\le\gamma<1$ with
$\gamma H+(1-\gamma)r<s$. We will copy a fraction $\gamma$
of the blocks and use Lemma~\ref{lem:code} at rate $r$
on the rest. Copying arbitrary blocks could cost $\log2$
per site even on a low-entropy process. We therefore use
a high-probability list for the copied words. For every
small $\delta>0$, at all sufficiently large $k$ there is
a set $E_k$ of $k$-words with
\[
          \kappa(Y^k\in E_k)>1-\delta,\qquad
                        |E_k|\le \exp(k(H+\delta)).
\]
Indeed the stationary Shannon--McMillan--Breiman theorem
\cite[Theorem~3.1.1]{Gray}
gives almost sure convergence of the information per
letter to the entropy of the ergodic component. Keep
words of mass at least $\exp(-k(H+\delta))$.

Take a periodic pattern of the two types of $k$-block
with proportions $\gamma,1-\gamma$. On the first type
copy an input word in $E_k$ and replace all other inputs
by a fixed word of $E_k$. On the second type apply
$g^{-1}Q(g\,\cdot)$ with one common uniform signed
permutation $g$. Average over all shifts of the pattern,
including the $k$ offsets. More precisely the rule at
fixed alignment commutes with the shift by the full
period, and we average the simultaneous translates of
the resulting joint law over a period. The new law is
invariant, the input profile is unchanged and the partner
remains independent of relative time.

For fixed $g$ and phase, counting words over periods
bounds the entropy of the union of all output shifts by
$\gamma(H+\delta)+(1-\gamma)r$ per site. There are only
finitely many phases and permutations. Hence the new law
is admissible at budget $s$ for small enough $\delta$.
Its score is at least
\[
     \big(\gamma+(1-\gamma)c_k\big)\E[z'_0Y_0]-2\delta
\]
by~\eqref{eq:code}. This holds even if the correlations
of the original partner with the input vary with relative
time, since the recoding uses only the partner. Take
$k\to\infty$ and $\delta\downarrow0$ and use~\eqref{eq:full}.
Maximizing the multiplier over the indicated choices gives
$C(s)$ up to $r_H$ by taking $\gamma=0$ and $r\uparrow s$.
Above $r_H$ mix the point $(r_H,C(r_H))$ with $(H,1)$,
approaching the budget from below. The endpoint $s=H$
is immediate. This proves~\eqref{eq:ratio}.

\subsection{One sequence of sources for the whole curve}

We construct a word law that behaves like the uniform cube
for moderate exponential tilts. Under a large tilt the
individual words in its support become visible. The two
terms in the maximum in~\eqref{eq:two} come from these
two effects.

\begin{lem}\label{lem:dictionary}
For fixed $0<H<\log2$ and all sufficiently large $k$ there
is a distribution of a sign word $U$ of length $k$, of
Shannon entropy $kH$, such that for all $t>0$,
\begin{equation}\label{eq:mgf}
 \sup_{v\in[-1,1]^k}\frac1k\log\E\exp(t U\cdot v)
 \le (1+\delta_k)\max\{\log\cosh t,\ t-H\},
 \qquad \delta_k=O_H\left(\frac{\log k}k\right).
\end{equation}
All nonconstant parity moments of $U$, the expectations of
products over nonempty sets of distinct indices, tend
uniformly to zero as $k\to\infty$.
\end{lem}

\begin{proof}
Choose $M=\lceil\exp(kH)/2\rceil$ antipodal pairs from
the sign cube uniformly without replacement. We use the
fact that for any positive function $F$ of a pair the
expected product of its $M$ sampled values is at most
$(\E F)^M$, where the expectation on the right is for
one uniform pair. This is Maclaurin's inequality. Indeed
averaging two values preserves their sum and increases
their product, so does not decrease the elementary symmetric
sum of order $M$. Repeatedly averaging the two extreme
values leads to the constant list, since each averaging
decreases the sum of squares by half the squared range.

For a vertex $v$ let $X=e^{-tk}\cosh(tu\cdot v)$ on
the pair $\{u,-u\}$. Then $0\le X\le1$ and its mean is
$e^{-tk}\cosh^k t$. Take $F=e^X$ and use
$e^x\le1+(e-1)x$ on $[0,1]$. The sum over sampled pairs
satisfies
\[
            \sum X\le(e-1)M e^{-tk}\cosh^k t+2k
\]
except on an event of probability at most $e^{-2k}$.
Take a union bound over all $2^k$ vertices and the grid
$\{0,1/k,\ldots,k\}$.

A nonconstant parity $W$ involving an even number of letters
is well defined on pairs and is a fair sign on the population.
Using $F=e^{sW}$ and $\cosh s\le e^{s^2/2}$ gives
\[
          \Pr\big(\abs{M^{-1}\textstyle\sum W}>d\big)
                         \le2e^{-Md^2/2}.
\]
With $d=e^{-kH/4}$ the union over all parities and the
preceding exceptional events still leaves a realization.

Use a fair choice of sign within each pair. Interpolate
between the uniform laws on the first $M-1$ pairs and on
all $M$ to get word entropy exactly $kH$. Each pair has
mass at most $1/(M-1)$ and even parity expectations change
by at most $2/M$. Odd parity expectations vanish. By
the first bound, the normalized log moment at any vertex
on the grid is at most
$\max\{\log\cosh t,t-H\}+O((\log k)/k)$.
Both the normalized log moment and the maximum are
$1$-Lipschitz in $t$. This gives~\eqref{eq:mgf} on
$[H/8,k]$, and for $t>k$ use $t/(t-H)\le k/(k-H)$.

Near zero an additive error would not suffice. At a
vertex, for $0<t<H/8$, expand in parities to get
\[
 \frac{\E e^{t U\cdot v}}{\cosh^k t}
  =\E\prod_{i<k}(1+v_i U_i\tanh t)
        \le 1+2e^{-kH/4}k^2 t^2 e^{kt}.
\]
The linear term is zero, and $\log\cosh t$ is bounded
below by a positive constant times $t^2$ in this range.
This proves the multiplicative estimate at every vertex.
Convexity in $v$ gives the entire cube.
\end{proof}

\begin{proof}[Sharpness in Theorem~\ref{th:two}]
Concatenate independent copies of $U$ with uniform phase.
This is an ergodic sign process of entropy $H$. Indeed,
the phase cycles transitively, and the $k$th power at
each phase is the independent word shift. Forgetting the
finite phase does not change the entropy. For fixed window
length the chance of straddling a word boundary tends to
zero. On interior windows all nonconstant parity moments
tend uniformly to zero by Lemma~\ref{lem:dictionary}.
Expanding word indicators proves weak convergence to fair
independent signs. Let $a^{(k)}$
be a generic name. Its diagonal joining at constant
relative-time law gives $\V_H=1$ by~\eqref{eq:full}.

Consider a joining at budget $s$ with a sign partner $Y$,
using again the invariant threshold if necessary. Forget
time and restore the phase of the input by a relatively
independent lift. Condition on phase zero at which position
zero begins a word. This conditional system is stationary
for the $k$th power. The partner now has entropy at most
$ks$ per word, since the $k$ conditional partner laws are
translates and their average has entropy at most $ks$
for this power. Using independence of the input words as
in Lemma~\ref{lem:fair} gives
$I_{\rm mut}(U;Y^k)\le ks$ in this conditional system.
For $t>0$, comparison of the conditional law of $U$ given
$Y^k=v$ to the exponential tilt of its marginal gives
\[
        t\E[U\cdot Y^k]\le ks+
                         \sup_v\log\E\exp(t U\cdot v).
\]
The original letter score is the left expectation divided
by $k$ before multiplication by $t$, by averaging the $k$
phases. Apply~\eqref{eq:mgf} and minimize over $t>0$.
Since $s\ge0$ the result is at most
$(1+\delta_k)L_H^*(s)$, also when $s=0$ by letting
$t\downarrow0$. Only the necessary bound in
Proposition~\ref{prop:budget} is used at zero.

For $H=\log2$ use a generic point for fair independent
signs at every $k$. The upper bound is Lemma~\ref{lem:fair}
applied after forgetting time. The lower bound has just
been proved.
\end{proof}

%% file: zero.tex
\section{The zero entropy endpoint}\label{sec:zero}

At zero entropy the score has a description by conditional
expectation. We also show why this budget was excluded from
Theorem~\ref{th:universal}. Here $\Pi_\nu$ denotes the
Pinsker factor of an invariant law $\nu$, that is, its
largest invariant sigma algebra of entropy zero. All sigma
algebras are completed modulo null sets.

\begin{thm}\label{th:zero}
For every real $|a_n|\le1$,
\begin{equation}\label{eq:zero}
             \V_0(a)=L_0(a)=\sup_{P\in\Prof} b_0(P).
\end{equation}
For invariant $P=\dd t\,\nu_t$ on time and the bilateral
input name $z'$, set
$G_i=\E_P[z'_i\mid\Pi_P]$ and $Q=\cL_P(t,G)$. Then
\begin{equation}\label{eq:right}
             \lim_{h\downarrow0} b_h(P)=b_0(P)=b(Q).
\end{equation}
In particular if $a$ is generic for $\nu$,
\begin{equation}\label{eq:pinsker}
  \lim_{h\downarrow0}\V_h(a)=\V_0(a)
                =\norm{\E_\nu[z'_0\mid\Pi_\nu]}_1 .
\end{equation}
\end{thm}

For the Veech condition and tests on all orbits of zero
entropy systems see Kanigowski, Ku\l aga-Przymus,
Lema\'nczyk and de la Rue \cite[Theorem~A]{KKLR}.
For arbitrary inputs the relative time in~\eqref{eq:right}
matters. For example every ordinary empirical limit of
the signs in~\eqref{eq:escape} has entropy zero. By
Lemma~\ref{lem:angle} it is a mixture of factors of rotations.
Yet $\V_0$ vanishes by Proposition~\ref{prop:sharp}.

\subsection{A model for a single task}

\begin{proof}[Proof of~\eqref{eq:zero}]
Take an admissible law at zero entropy and use a sign
partner with invariant law $\kappa$. We need a model of
$\kappa$ all of whose points are generic and whose topological
entropy is zero. Apply the pure strictly uniform model theorem
of Downarowicz and Weiss \cite[Theorem~3.2]{DWpure}. In the
bilateral sign shift use as their Borel set $K$ the ergodic
laws of entropy zero. This set carries the decomposition of
$\kappa$ and includes fixed points and aperiodic measures,
so the exceptional case concerning periods does not apply.
The model realizes $\kappa$ up to isomorphism, and purity
places every ergodic law in the prescribed isomorphism
classes. The variational principle gives entropy zero.
Write this model as a compact bilateral shift $W$ by
recording whole orbits. Move the partner to it as in
Section~\ref{sec:universal}.

We need only one target, so construct one name in
Section~\ref{sec:lift}. Omit the requirement
\eqref{eq:budgetblocks} and omit correction by
Lemma~\ref{lem:write}, keeping the other choices, including
the growing padding. Sampling and the discrepancy estimates
are unchanged. Retain just $W$ and the orbit closure of this
name. Every fixed rank occupies only finitely many sites.
Origins escaping to infinity therefore have the tail
description for growing ranks in Section~\ref{sec:lift},
or give a constant name at the negative end. All empirical
limits are supported on $W$ or the constant name. Hence the
entropy is zero. Continuous approximation of the original
coordinate as in the proof of Theorem~\ref{th:universal}
gives the reverse bound to Proposition~\ref{prop:budget}.
\end{proof}

\subsection{An estimate from the remote past}

Let $U,Y$ be jointly stationary, with $U$ finite valued,
$|U_i|\le M$ and $|Y_i|\le1$. Suppose $Y$ has entropy
at most $h$. Put $\mathcal F_{-k}=\sigma(U_i:i\le-k)$.
We use
\begin{equation}\label{eq:past}
       \abs{\E U_0Y_0}\le
        \norm{\E(U_0\mid\mathcal F_{-k})}_1+M\sqrt{2kh}.
\end{equation}
It suffices to prove this for finite $Y$ by quantization.
Write $h(U)$ for the entropy rate. We have
\[
      h(U)\le h(Y)+H(U_0\mid U_{<0},Y_\Z).
\]
Indeed, in the entropy of a block of $n$ letters of $U$
adjoin the corresponding $Y$ block enlarged by $m$ letters
on each side. Expose this enlarged block first. For all
but the first $m$ letters of $U$ keep the preceding $m$
letters and the radius-$m$ window of $Y$ as conditioning.
Divide by $n$ and let $n$, then $m$, go to infinity.
By the chain rule the conditional mutual information of
$U_{-k+1},\ldots,U_0$ with $Y_\Z$ given $\mathcal F_{-k}$
is exactly $k(h(U)-H(U_0\mid U_{<0},Y_\Z))$, hence at
most $kh$. Pinsker's inequality and Jensen's inequality
bound the $L^1$ change of the conditional mean of $U_0$
upon adding $Y_\Z$ by $M\sqrt{2kh}$. This proves~\eqref{eq:past}.

The remote past $\mathcal T=\bigcap_k\mathcal F_{-k}$ has
entropy zero. For any finite partition of this factor let
$D$ be its name process. The joint process $(U,D)$ has
the same entropy as $U$. But
\[
               H(U^n,D^n)\ge H(D^n)+nh(U),
\]
since all of $D$ is measurable in the past preceding the
$U$ block. Thus $h(D)=0$.

\begin{proof}[Proof of~\eqref{eq:right} and~\eqref{eq:pinsker}]
Apply~\eqref{eq:past} with $U$ a finite quantization within
$\eps$ of the process $z'-G$. Its remote past is contained
in $\Pi_P$. Hence the projection of $U_0$ on this past has
norm at most $\eps$ in $L^1$. First let $h\downarrow0$,
then $k\to\infty$ by reverse martingale convergence, then
$\eps\downarrow0$. The contribution of $z'_0-G_0$ tends
to zero uniformly over the admissible partners. Replacing
$z'$ by $G$ gives the upper bound $b(Q)$ from
Section~\ref{sec:blocks}.

Conversely, take a maximizing sign partner $Y$ for $b(Q)$.
Lift the joining to $P$ by conditional independence over
$(t,G)$. Put $Y'_i=\E[Y_i\mid\Pi_{\cL(Y)}]$, using the
Pinsker factor of the partner alone. Then $Y'$ has zero
entropy and is independent of $t$. Since $G$ has zero
entropy, the preceding remote-past argument in the reverse
direction gives $\E(G_0(Y_0-Y'_0))=0$. By the choice of
lift,
\[
         \E z'_0Y'_0=\E G_0Y'_0=\E G_0Y_0=b(Q).
\]
Here $t$ belongs to the Pinsker factor, so the conditional
expectation of $z'_0$ given $(t,G)$ is $G_0$. This proves
\eqref{eq:right}. For a generic input the only profile is
$\dd t\,\nu$. Forget time and use the remote-past bound
with $\nu$ alone for the upper estimate in~\eqref{eq:pinsker}.
For the lower one take the signs of the Pinsker projections
under $\nu$ and an independent time. Apply~\eqref{eq:zero}
and~\eqref{eq:full}.
\end{proof}

\subsection{No common system at zero entropy}

Serafin \cite{Ser} proved the nonexistence of a universal
zero entropy system. See also Veprev \cite{Vep} for amenable
groups. Even detection, with no isomorphisms required, fails
in the following sense. We use disjointness in the sense of
joinings. For Baire category and disjointness see \cite{Jun}.

\begin{prop}\label{prop:avoid}
Given any countable list of systems of topological entropy
zero, some sign sequence $a$ generic for an ergodic law
has $\V_0(a)=1$ while for every system $(X,S)$ on the list
and every $f\in C(X)$,
\[
     \lim_{N\to\infty}\sup_{x\in X}
          \left|\frac1N\sum_{n<N}a_n f(S^nx)\right|=0 .
\]
\end{prop}

\begin{proof}
Use the compact space of invariant laws of the bilateral
sign shift symmetric under global sign reversal.
Zero entropy is a dense $G_\delta$. Indeed entropy is the
infimum of the normalized block entropies. Periodic orbit
laws symmetrized by sign reversal are dense. To approximate
a law on a fixed window, concatenate many independent long
words drawn from it and repeat periodically. The mean of
the interior word frequencies approaches the desired
frequencies and the boundaries cost a vanishing fraction.
Then symmetrize.

For fixed $X$, disjointness from every invariant law on
$X$ is a $G_\delta$ condition. For each positive integer
$m$, the first marginals of invariant joint laws at weak
distance at least $1/m$ from the product of their marginals
form a compact set. Disjointness is also dense. To see
this, factors of independent processes are disjoint from
zero entropy laws. Any joining lifts to the independent
process by conditional independence over its factor,
using natural extensions first for noninvertible systems.
The common factor is then invertible, so the conditional
laws are equivariant. A nonproduct lift
would give a finite reading of a finite block of independent
coordinates and a finite reading of the other system with
positive mutual information. Repeating over disjoint
blocks would give at least that much entropy per block
in the second system, by the information inequality of
Lemma~\ref{lem:fair}.

Such factors approximate every symmetric law. At each
integer $j$ place a uniform priority in $[0,1]$ and a
whole name $W^{(j)}$ drawn from the law, all independently.
At $i$ choose $j$ of largest priority in $[i,i+L)$ and
output $W^{(j)}_{i-j}$. The rule commutes with translation
and the law is symmetric. On a fixed window all sites
choose the same $j$ with probability tending to one, since
the maximum on the union lies in the intersection with
that probability. On this event the window has exactly
the required law.

Apply Baire's theorem, adding the identity on two points
to the list to ensure ergodicity. Indeed any nontrivial
invariant set would allow a nonproduct joining with an
identity action. Take a generic point $a$ of the resulting
law. Formula~\eqref{eq:pinsker} gives the value one. Any
subsequential joint empirical limit, allowing the point
of $X$ to vary with $N$, is a product with centered first
coordinate. This gives the stated uniform limit.
\end{proof}

%% file: curves.tex
\section{Which curves can occur?}\label{sec:curves}

The comparison of two budgets might leave room for
additional restrictions involving three or more budgets.
We show there are none. We will use the invisible weight
from the beginning of the paper to control how much of a
stationary source can contribute to a prefix.

\begin{thm}\label{th:curves}
A function $v:[0,\infty]\to\R$ has the form
$v(s)=\V_s(a)$ for some real $|a_n|\le1$ if and only if
\begin{enumerate}
\item $0\le v\le1$, $v$ is nondecreasing and is constant
on $[\log2,\infty]$,
\item $v(s)\ge L_H^*(s)v(H)$ for $0<s<H\le\log2$.
\end{enumerate}
Every such function is realized by a single sign sequence.
\end{thm}

For example $v=\max\{d,C\}$, $0<d<1$, satisfies the
conditions, since both the constant curve and $C$ do and
the inequalities are preserved under taking maxima. This
curve is flat on a nontrivial initial interval and then
increases, so concavity fails. All the curves are continuous
at positive finite budgets by $L_H^*(s)\ge s/H$ for
$s\le H$. At zero any value between zero and the right
limit is allowed. In particular one can have $\V_0=0$
and $\V_s=1$ for every $s>0$, despite~\eqref{eq:right}.

\begin{proof}
Necessity follows from the definitions, \eqref{eq:equal}
and Theorem~\ref{th:two}. For sufficiency assume $v(0)<1$
and $v(\log2)>0$, since the two extreme constant curves
come from the constant $1$ and~\eqref{eq:escape}.

Choose a countable dense list of budgets in $(0,\log2]$
including $\log2$, repeating each infinitely often.
For its $i$th entry $H_i$ use Theorem~\ref{th:two}
to choose an ergodic sign law $\nu_i$ of entropy $H_i$
with multiplier error $0<\delta_i\le1/i$ and weak distance
at most $1/i$ from the independent fair law $\nu_*$.
That is, each generic name of this law has
$\V_s\le(1+\delta_i)L_{H_i}^*(s)$ at all $0\le s\le\log2$.
For $H_i=\log2$ take $\nu_*$ itself. Put
\[
                         p_i=\frac{v(H_i)}{1+2\delta_i}.
\]
If $v(0)>0$ add a special index with law concentrated on
the constant $1$ and $p_i=v(0)$. All fractions lie in
$(0,1)$ by the second condition on $v$.

\subsect{Placing the sources}
For each index fix a generic name. Schedule the indices
as $i_m$, each appearing infinitely often. Fix an
enumeration of the sign cylinders. For the name at stage
$m$ choose $B_m$ so that all prefix frequencies from
length $B_m$ onwards approximate the first $m$ cylinder
probabilities within $1/m$. With $E_0=0$ choose integers
\[
  D_m\ge m(1+E_{m-1}+B_m),\qquad
                E_m=\left\lfloor D_m/(1-p_{i_m})\right\rfloor ,
\]
taking $D_m$ large enough for $E_m>D_m$.
On $[D_m,E_m)$ write the prefix of the chosen name.
At every other site put the sign in~\eqref{eq:escape},
using the absolute index $n$ and any initial letter.
This defines $a$.

\subsect{All possible stopping times}
Consider any profile and take a subsequence yielding it,
with $D_m\le N<D_{m+1}$. Earlier inserted words are confined
to $[0,E_{m-1})$ of length $o(N)$. Pass to a subsequence
on which $i_m$ is constant or tends to infinity, $p_{i_m}$
has a limit, $\log N\bmod1$ converges and the two ends of
\[
              [D_m/N,\min(1,E_m/N))
\]
converge. The limiting interval has length
$\ell\le\lim p_{i_m}$, since the largest fraction of a
prefix occupied by this word is attained at $E_m$.
Inside this interval the conditional name law is
$\nu_i$ for a fixed index, or $\nu_*$ if the index
escapes. This follows by subtracting prefix counts.
Lengths below $B_m$ contribute $o(N)$, and the boundaries
cost a bounded number of sites for each fixed cylinder.

On the complement the conditional law is the sign of a
rotation from Lemma~\ref{lem:angle}. Its contribution to
every admissible score is zero there, time by time almost
everywhere, by the character argument of
Proposition~\ref{prop:sharp}. On the inserted interval each
joining with the fixed partner is bounded in score by the
generic value for the corresponding law. Indeed such a
joining taken constant over all times would be admissible
for a generic name, so use~\eqref{eq:full} and
\eqref{eq:zero}. For an ordinary fixed index the score over
the full prefix is thus at most
\[
        p_i(1+\delta_i)L_{H_i}^*(s)\le v(s).
\]
This uses monotonicity when $s\ge H_i$. A special index
contributes at most $v(0)$. When the index escapes we get
at most $v(\log2)C(s)\le v(s)$. These estimates bound
$\V_s(a)$ from above at every budget.

\subsect{Recovering each value}
For a fixed index take endpoints $E_m$ with $i_m=i$.
In the limit the inserted interval has length $p_i$.
Use the partner law $\nu_i$ throughout, the diagonal
joining on that interval and the product elsewhere.
The score at $H_i$ is $p_i$ for an ordinary index and at
zero is $v(0)$ for the special one. This uses centering of
the rotation sign on the complement. Apply~\eqref{eq:full}
or~\eqref{eq:zero}, then let the errors for each repeated
budget go to zero. Continuity on $(0,\log2]$ proves the
claim.
\end{proof}

There can also be a failure of attainment even when one
varies both the system and the observation. Fix
$0<H<\log2$ and use only this budget repeatedly in the
construction, with $p_i=1/(1+2\delta_i)$. The target
$v=L_H^*$, extended by one beyond $\log2$, satisfies the
comparisons by Theorem~\ref{th:two}, as a pointwise limit
of admissible curves. The preceding upper bounds still
hold, and $\V_H=1$ gives all lower bounds. For
$0<s<\log2$ a fixed index gives a strict loss from the
choice of $p_i$. An escaping index gives strict inequality
for every joining by Lemma~\ref{lem:fair}, since the
conditional input is then fair and independent on the
inserted interval. Thus no admissible law attains the
positive supremum at such $s$. Any point and observation
attaining it would give such a law by compactness.

%% file: arithmetic.tex
\section{Liouville, a four-sign product and M\"obius}\label{sec:arith}

The fair signs determining the coefficient in
Theorem~\ref{th:two} occur for two concrete arithmetic
weights. We include the squarefree case to distinguish
the cost per site from the cost per nonzero entry.
Let $\lambda(n)=(-1)^{\Omega(n)}$, where prime factors are
counted with multiplicity, and let $\mu$ be the M\"obius
function. For $n\ge1$ write
\[
      q(n)=\lambda(n)\lambda(n+1)\lambda(3n+1)\lambda(3n+2).
\]
Use $a_i=a(i+1)$ for each choice $a=\lambda,q,\mu$.
For $1\le U<V$ write
\[
 \mathcal H_{U,V}(a,x,f)=
 \frac{\displaystyle\sum_{U<n\le V} a(n) f(S^{n-1}x)/n}
      {\displaystyle\sum_{U<n\le V} 1/n}
\]
when the denominator is positive.

\begin{cor}\label{cor:arithmetic}
For every $0<h\le\infty$, the system $X_h$ in
Theorem~\ref{th:universal} can be used for all three
weights with
\begin{equation}\label{eq:arith}
         \V_h(a)=C_\rho(h):=\rho C(h/\rho),\qquad
        \rho=
        \begin{cases}
         1 & (a=\lambda,q),\\
         6/\pi^2 & (a=\mu).
        \end{cases}
\end{equation}
In that system there is a single point $x$ for which the
supremum over observations of norm at most one is the
right side, both in~\eqref{eq:cor} and for upper limits
in absolute value of $\mathcal H_{U,V}$ as $V/U\to\infty$.
For each weight the two suprema can be approached on the
same subsequences of right endpoints, allowing the
subsequences and observations to depend on the weight
and accuracy. One can impose $V/U\le G(V)$ for any given
$G(V)\to\infty$. If $0<h<\rho\log2$, a fixed observation
and point cannot attain either supremum.
At $h=0$ the formula for $\V_0(a)$ in~\eqref{eq:arith}
still holds, with no assertion of universality.
\end{cor}

\begin{proof}
\subsect{The input law}
All three weights are generic for a process $A_i=M_i\xi_i$
with independent fair signs $\xi_i$ independent of an
ergodic binary mask $M_i$ of mean $\rho$. For $\lambda$
and $q$ the mask is constant one. This follows from the
ordinary affine Liouville correlations of Vojdanovski
\cite[Theorem~1]{V}, as in \cite[Section~3]{Models}.
For clarity, complete multiplicativity gives
\[
                    q(n)=\prod_{j=0}^3\lambda(3n+j).
\]
In a product over distinct shifts cancel repeated factors
in pairs. The smallest offset occurs just once, so at
least one factor remains. The remaining forms have
distinct roots. The same cancellation theorem applies on
every fixed arithmetic progression by substitution.

For $\mu$ use $\lambda$ times the squarefree indicator.
A finite truncation of the squarefree tests is periodic.
At a fixed shift the upper density of errors from primes
$p>P$ is at most $\sum_{p>P}p^{-2}$ by counting multiples
of $p^2$. Thus finite products of distinct signs have mean
zero also with prescribed mask tests. Expanding sign
indicators gives the asserted law with
\[
        M_i=\ind_{\{R_p+i\ne0\bmod p^2\text{ for every prime }p\}},
\]
where $R_p$ are independent uniform residues modulo $p^2$.
The residue translation is ergodic by the Chinese remainder
theorem on finite projections. Its mask has mean
$\prod_p(1-p^{-2})=6/\pi^2$. The signed law is ergodic
by mixing of the independent signs. See \cite{ELR,EKLR}
for the mask and the implication from Chowla correlations.

\subsect{Upper bounds}
We use the following part of \cite[Proposition~3.1]{Models}.
For this signed law and a fixed ergodic probability-preserving
automorphism of entropy $r$, the supremum of $\E[A_0 f]$
over joinings and real observations $|f|\le1$ of the
automorphism is $C_\rho(r)$, with strict inequality for
each joining and observation if $0<r<\rho\log 2$.
For the two unmasked weights the upper estimate and
rigidity also follow from Lemma~\ref{lem:fair}.

Every stationary joining with a partner whose component
entropies are at most $h$ therefore satisfies the required
upper bound. In the ergodic decomposition almost every
first marginal remains the signed law, and the component
bounds integrate. In the interior range they are strictly
below $C_\rho(h)$ almost everywhere, either by strict
increase or by rigidity at $h$. This applies to each
maximizing subsequential limit for a fixed point and
observation. At zero it gives the claimed value directly.

For harmonic windows the same marginal laws occur. For
any bounded sequence with Ces\`aro mean $m$, partial
summation applied to prefix discrepancies $o(N)$ gives
harmonic averages tending to $m$ on all windows with
$V/U\to\infty$. Indeed for any $\eps>0$ the numerator
discrepancy is at most $O_\eps(1)+O(\eps\log(V/U))$,
uniformly for $1\le U<V$. The harmonic denominator is
$\log(V/U)+O(1)$ in this range.
The window weights after normalization change by $o(1)$
in total variation under a unit shift. Thus joint limits
are invariant with the same prescribed marginals.

\subsect{One point for the lower bounds}
Choose one ergodic automorphism of entropy
$\min(h,\log2)$, for instance a Bernoulli shift. Use its
copy in $W$ from the construction of $X_h$. Denote that
law by $\kappa$. For each weight choose joinings with
this copy and observations approaching the score in
\eqref{eq:arith}, using the same proposition of
\cite{Models}. Bounded continuous observations suffice
by approximation in $L^1(\kappa)$ and extension to $X_h$.
Each joining $\theta$ gives an admissible target
$\dd t\,\theta$ because the input is generic.
Theorem~\ref{th:lift} supplies one $x$ for all these
targets.

Along the subsequence giving $\dd t\,\theta$, the ordinary
correlation tends to the desired integral. For any fixed
$L>0$ the same holds for the harmonic window
$(Ne^{-L},N]$, by testing with
$t^{-1}\ind_{(e^{-L},1]}(t)$ and dividing by $L$.
The shift from $i$ to $i+1$ in the time coordinate is
harmless for fixed $L$, since the relative-time marginal
has no atoms. Diagonalize over $L=1,2,\ldots$, choosing
$N$ so large at each step that $Ne^{-L}\ge1$ and
$G(N)\ge e^L$. This proves the corollary.
\end{proof}

Thus the entropy comparison with $\B$ is sharp on
Liouville and on the four-sign product. The obstruction
to Bohr chaos in these same systems comes from an
entirely different sign sequence,~\eqref{eq:escape}.

%% file: references.tex
\par
\subsect{Arithmetic input and assistance}
Vojdanovski's proof with Codex \cite{V} uses the Dirichlet
case of \cite[Corollary~1.2]{OAI}. For the affine Liouville
input we also obtained a Lean~4.35.0 check using the compact
GRH formalization from Alp\"oge's work with Claude
\cite{Alpoge}, as described in \cite[closing note]{Pouly}.
This check does not cover the dynamical or coding arguments.
OpenAI Codex (GPT-6) provided substantial assistance with
research, proofs, literature searches, writing, internal
review and preparation of the files. No part is claimed
to have been verified and understood by a human.